\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,textwidth=149mm,textheight=231mm,centering,headsep=6mm]{geometry}
\usepackage{xcolor}
\definecolor{inklink}{HTML}{125267}
\usepackage[colorlinks=true,linkcolor=inklink,citecolor=inklink,urlcolor=inklink,
  pdfdisplaydoctitle=true,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\End}{\operatorname{End}}
\newcommand{\PP}{\mathbb P}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ee}{\operatorname{ev}}

\allowdisplaybreaks[1]
\hypersetup{pdftitle={Repeated isogeny factors of Jacobians and the genus of generating curves},
  pdfauthor={Ziqian Wang}}
\title[Repeated factors of Jacobians]{Repeated isogeny factors of Jacobians\\
 and the genus of generating curves}
\author{Ziqian Wang}
\date{}
\begin{document}
\begin{abstract}
Let $A$ be a very general principally polarized complex
abelian variety of dimension $g$. We prove that if the
Jacobian of a smooth curve is isogenous to $A^l\times F$,
then $\dim F\ge3g^2/4-O(g)$ uniformly in $l\ge1$.
For $g\ge5$ one always has $\dim F\ge g$.
For a very general tuple of factors the quadratic bound
extends to the sum of the squares of their dimensions.
We also give bounds allowing arbitrary additional factors
from a prescribed countable collection.
For one copy we obtain a more precise genus bound by
combining the period differential with products of
evaluation spaces on a moving canonical divisor.
For repeated copies, the residue pairing separates
the deformation of the quotient from the action on its
multiplicity space. A degeneration in one toric direction
supplies variation with the limiting quotient fixed.
\end{abstract}
\maketitle

\section{Introduction}

We work over $\C$. All curves whose Jacobians occur in the
statements are smooth, connected and projective.
We write $\Acal_g$ for the moduli space of principally
polarized abelian varieties of dimension $g$, and $\sim$
for isogeny of abelian varieties, with no requirement on
polarizations. Very general means outside a countable
union of proper closed algebraic subvarieties.

Every abelian variety is a quotient of a Jacobian. Write
$\gamma(g)$ for the least possible genus of a curve $C$
with a surjection $J(C)\to A$ for very general $[A]\in\Acal_g$.
Equivalently, there must be a map $C\to A$ whose image
generates $A$ up to translation. Taking all powers of $A$
leads to a different question. How small can the remaining
factor be after the prescribed copies are removed?
In a decomposition
\begin{equation}\label{many}
                       J(C)\sim A^l\times F,\qquad l\ge1 ,
\end{equation}
a bound on the genus alone loses $lg$ when converted to a bound
on $\dim F$. We show that the leading coefficient obtainable
for one copy also holds for the remaining dimension,
independently of the number of copies.

\begin{thm}\label{intro:main}
Let $[A]\in\Acal_g$ be very general. Simultaneously for all
decompositions \eqref{many}, one has
\[
             \dim F\ge g \quad (g\ge5),\qquad
             \dim F\ge\left\lceil
               \frac{3(g-1)^2}{4}-5(g-1)\right\rceil
                         \quad(g\ge82).
\]
Further copies of $A$ in $F$ are allowed.
\end{thm}

The first assertion is sharp as a threshold on $g$, since
$\gamma(4)=7$. De Gaay Fortman and Schreieder
\cite[Theorem~1.2]{DFS} proved that $F=0$ is impossible
for $g\ge4$ and any $l$. We use their description of
point differences on the dual graph of a nodal curve.
We also use Xiao's bound \cite{Xiao} on the relative
irregularity of a fibred surface.

The results extend to independent factors. Suppose
$(A_i)$ is very general in a finite nonempty ordered product
$\prod_i\Acal_{g_i}$, and set $\mu=\min_i g_i$.
The following estimates are simultaneous in the positive
integers $l_i$.
\begin{itemize}
\item If $J(C)\sim\prod_i A_i^{l_i}\times F$ and $\mu\ge110$,
then Theorem~\ref{br:joint} gives
\[
                 \dim F\ge (3/4-20/\mu)\sum_i g_i^2 .
\]
\item Fix any countable collection of abelian varieties
\emph{before} choosing the tuple. Suppose that
$J(C)\sim \prod_i A_i^{l_i}\times F_0\times F$ with
$F_0$ in this collection. Theorems~\ref{br:freeall}
and~\ref{br:freehalf} give
\[
    \dim F\ge
     \begin{cases}
         \displaystyle \sum_i(g_i-1)(g_i-2)/12 &(\mu\ge4),\\[2pt]
         \displaystyle (1/2-10/\mu)\sum_i g_i^2 &(\mu\ge110).
     \end{cases}
\]
Both inequalities apply in the overlapping range. In particular
we may allow $F_0$ to be any abelian variety defined over
$\overline{\Q}$, with no bound on its dimension.
\end{itemize}
These are geometric results for very general complex tuples.
They make no assertion about simultaneously specializing
all the multiplicities to an algebraic point.

\subsection{One copy and families}
The estimate $\gamma(g)\ge\binom g2+1$ for $g\ge4$ is due
to Pirola \cite{Pir}, with equality only in dimensions four
and five, as recalled in \cite[Question~1.1 and the subsequent
discussion]{Tsi}. Bardelli, Ciliberto and Verra \cite{BCV}
give the small values $7$ and $11$. For larger dimensions
we obtain
\begin{equation}\label{intro:single}
  \gamma(6)\ge24,\qquad
  \gamma(g)\ge\left\lceil (3g^2-3g+10)/4\right\rceil
                         \quad(g\ge7).
\end{equation}
The main term already follows from the next dimension
estimate. Theorem~\ref{br:residue} improves the linear term.
The additional finite improvement in \eqref{intro:single}
is proved separately in Appendix~\ref{app:sections}, using
theorems on points in symmetric position. No statement about
powers depends on this appendix.

For an irreducible subvariety $S\subset\Acal_g$, let
$\gamma(S)$ denote the minimum genus for a very general
member. It is finite by the complete-intersection construction.
For each fixed genus the existence of a surjection is a
countable union of constructible conditions, by parametrizing
the graphs of homomorphisms at finite level with fixed
Hilbert polynomials. Hence the minimum is constant at very
general points. Put
\[
       u=g-1,\qquad q=\binom g2,\qquad
       \lambda(u,d)=(3d+1-2u)/2 .
\]
\begin{thm}\label{family}
Suppose $g\ge6$ and $d=\dim S-g\ge 3(g-1)$. Then
\[
                       \gamma(S)\ge 1+\lceil\lambda(u,d)\rceil .
\]
\end{thm}
\begin{cor}\label{genus}
For $g\ge6$ we have $\gamma(g)\ge\lceil(3g^2-7g+10)/4\rceil$.
\end{cor}
No simplicity hypothesis is needed. In degree two, taking
the trace is either injective on the full system of
differentials from the quotient or zero on that system.

\subsection{Outline}
The period differential gives independence of quadratic
products from the quotient modulo mixed products.
Evaluation at the moving zeros of a differential transfers
these conditions to spaces with coordinatewise multiplication.
A symmetric factorization of multiplication in two steps
converts independence of quadrics into growth of the mixed
products. For a full-dimensional family we also use the
residue pairing. Its matrix calculation for one copy has
a version with a symmetric endomorphism of the multiplicity
space, which is the main input for large powers.

For a moving family of curves carrying a fixed power, the
multiplicity is bounded in terms of the complementary
dimension by Xiao's inequality. To obtain such movement
we keep one point difference from a rank-one degeneration.
If the complement acquires extra copies in the limit, we
must either retain a sum of point differences or account
for the new copies in the induction. The proof of the
small-dimensional threshold uses the equality case of
a product bound and starts the induction for large dimensions.

\section{Products of evaluation spaces}

On $\C^N$ use coordinatewise multiplication and denote by $XY$
the span of all products from two subspaces. A subspace of
dimension $a$ is in \emph{uniform position} if any $a$
coordinates give an isomorphism onto $\C^a$. In coding
terminology this is the MDS property. Write $\supp(V)$ for
the set of coordinates not identically zero on $V$.

\begin{lem}\label{eval}
Let $X\subset\C^N$ have dimension $a\ge1$ and be in uniform
position. For any nonzero $V\subset\C^N$,
\[
               \dim XV\ge \min\{|\supp(V)|,a+\dim V-1\}.
\]
\end{lem}
\begin{proof}
Choose $\dim V$ coordinates on which $V$ restricts
isomorphically and add up to $a-1$ more coordinates from
its support. On the first set take the delta basis of $V$.
For each basis vector use a member of $X$ taking value one at
its distinguished coordinate and vanishing on the added set.
This obtains the first delta vectors on the union. For an
added coordinate use a basis vector nonzero there and a member
of $X$ vanishing at the other added coordinates and at that
basis vector's distinguished coordinate. Prescribe the value
at the desired coordinate to give one. This proves surjectivity
on the union.
\end{proof}

We need an additive estimate at the intermediate step. One
can compare the minimum-ratio method of \cite{Pet,Lec,BL}.
Our argument uses the symmetry after quotienting by the
spaces already reached in the first step.
\begin{lem}[Symmetric two-step products]\label{br:sym}
Let $V,P,Q$ be finite-dimensional vector spaces. Suppose
$b_i:V\to P$ and $c_i:P\to Q$ satisfy
\[
                 c_i b_j=c_j b_i\quad\text{for all } i,j .
\]
There are subspaces $V'\subset V$, $Q'\subset Q$ such that
\[
      c_i b_j V'\subset Q'\quad\text{for all } i,j,\qquad
      \operatorname{codim}_V V'+\dim Q'\le\dim P.
\]
\end{lem}
\begin{proof}
Induct on $\dim P$. If all $b_i$ and $c_i$ are zero,
take $V'=V$ and $Q'=0$. Otherwise fix $i$ such that
$\max\{\operatorname{rk} b_i,\operatorname{rk} c_i\}>0$.
We may assume $\operatorname{rk} b_i\le\operatorname{rk} c_i$.
Indeed the dual system $c_j^\vee,b_j^\vee$ satisfies the
same symmetry, and a solution $W\subset Q^\vee$,
$T\subset V^\vee$ for that system yields the solution
$V'=T^\perp$, $Q'=W^\perp$ of the same cost.

Set $V_0=\ker b_i$ and $P_0=\ker c_i$. All $b_j$ carry
$V_0$ into $P_0$ by symmetry. Apply induction to the
restricted system $V_0\to P_0\to Q$, since $\dim P_0<\dim P$.
For the resulting $V'\subset V_0$ and $Q'\subset Q$,
\[
 \operatorname{codim}_V V'+\dim Q'
 \le\operatorname{rk} b_i+\dim P_0\le\dim P .
\]
\end{proof}

\begin{lem}[Growth in two steps]\label{br:two}
Let $X\subset\C^N$ have full support and $\dim Y=t>0$.
If $\dim X^2 V\ge \dim V+D$ for every nonzero $V\subset Y$,
then
\[
                 \dim XY\ge t+\min\{t,D/2\}.
\]
\end{lem}
\begin{proof}
Divide $X$ coordinatewise by a member with no zero coordinate.
This does not change any of the relevant dimensions, and now
$1\in X$. Put $R=XY$, $P=R/Y$, $Q=X^2Y/R$ and $s=\dim P$.
If $s\ge t$ we are done. Otherwise, for a basis $x_i$ of
$X$ let $b_i:Y\to P$ and $c_i:P\to Q$ be the induced
multiplication maps. The latter are well-defined since
$x_iY\subset R$. Commutativity gives $c_i b_j=c_j b_i$.
By Lemma~\ref{br:sym} there is a subspace $V\subset Y$
of codimension $e\le s<t$ with
\[
                 \dim (X^2 V+R)/R\le s-e.
\]
In particular $V\ne0$. Hence
\[
   t-e+D\le\dim X^2 V\le\dim R+s-e=t+2s-e,
\]
as required.
\end{proof}

\section{The moving divisor}

First take $n=\gamma(S)$ and a family of genus-$n$ curves with
surjections onto the abelian varieties, dominating $S$.
Work at a general smooth point of a dominating parameter space,
using finite level structures and generic smoothness. We may
also require that the quotient $A$ admit no
surjection from a Jacobian of smaller genus. This very general
condition can be imposed after the open conditions just stated.
Write
\[
       H=H^0(C,K_C)=U\oplus T,\qquad
       U=f^*H^0(A,\Omega_A^1),\qquad \dim U=g ,
\]
where $f:C\to A$ induces the quotient, and $T$ is the
orthogonal complement with respect to the Hodge metric. The
decomposition comes from the orthogonal decomposition of the
rational polarized variation of Hodge structure. It is immaterial
how one chooses the translation in $f$. The next two lemmas
also apply without minimality whenever we have such a
dominant family, using its actual quotient dimension and
moduli dimension.

\begin{lem}\label{variation}
For products in $H^0(C,2K_C)$ we have
\begin{equation}\label{diff}
                        \dim (U^2+UT)/UT\ge\dim S .
\end{equation}
\end{lem}
\begin{proof}
The differential of the period map of the curve, paired
with two holomorphic differentials, is the Kodaira--Spencer
class paired by Serre duality with their product
\cite{Lan}. The mixed block vanishes since the two
rational summands are flat and orthogonal. The $U$-block has
rank at least $\dim S$ as a linear map from the parameter
tangent space to $\Sym^2 U^\vee$. In fact it is the variation
of the Hodge filtration of the quotient, identified by the
injection on cohomology. In a flat marking, the derivative
of this filtration has rank $\dim S$ by dominance and generic
smoothness. Identifying the quotient of the filtration with
the dual via the induced polarization is an isomorphism,
also when that polarization differs from the prescribed one.
Thus the period differential on the $U$-block factors through
the dual of the indicated quotient of products, proving
\eqref{diff}.
\end{proof}

Let $R$ be the base divisor of $U$, with its full multiplicities.
Write $r=\deg R$. A general $\alpha\in U$ has divisor
$R+D$ with $D$ reduced and disjoint from $R$, by Bertini
on the moving system. Put
\[
          N=2n-2-r=2x,\qquad x=n-1-r/2 ,
          \qquad X=\ee_D U,\quad Y=\ee_D T.
\]
Use a common trivialization of $K_C$ along $D$ and its square
for products. The number $x$ may be a half-integer.

\begin{lem}\label{budget}
We have
\begin{align}
                 \dim X&=u,\qquad \dim Y\ge x-u,\label{dimy}\\
       \dim(X^2+XY)/XY&\ge d,\qquad
                 \dim XY\le 2x-1-d.             \label{budgeteq}
\end{align}
\end{lem}
\begin{proof}
Every section of $U$ vanishing on $D$ is a constant times
$\alpha$. The kernel of evaluation on $H$ has dimension
$h^0(\mathcal O_C(R))$ since $K_C(-D)\simeq\mathcal O_C(R)$.
It contains $\alpha\notin T$. By Clifford's inequality
$h^0(\mathcal O_C(R))\le1+r/2$ since this divisor is effective and
$K_C(-R)$ has at least $g$ sections. Thus $T$ loses at most
$r/2$ dimensions. This gives \eqref{dimy}.

All products in $U H$ vanish on $R$, so the kernel on
$U H=U^2+UT$ is precisely $\alpha H$. Indeed division by
$\alpha$ leaves a regular differential when the product sum
also vanishes on $D$. Modulo $UT$ this costs at most $g$
dimensions, because $\alpha T\subset UT$. Apply
Lemma~\ref{variation}. Finally the evaluation of $U H$ lies
in a hyperplane. For $\omega\in U H$, the differential
$\omega/\alpha$ has at most simple poles at $D$ and no
others. Its total residue vanishes, a linear relation with
all coefficients nonzero on the $N$ values of $\omega$.
This proves \eqref{budgeteq}.
\end{proof}

\subsection{Uniform position}
Let $\phi:C\to\PP^{g-1}$ be defined by the moving system of
$U$, and let $a$ be the degree onto its image. A general
hyperplane cuts $N/a$ distinct points of that image.
Evaluation there of any fixed space of sections on the
normalization of the image is in uniform position, in
trivializations of the corresponding line bundle. In fact
the monodromy of the general hyperplane section of an
irreducible nondegenerate curve in characteristic zero
is the full symmetric group \cite{Har}. Recall that ordered
pairs of distinct smooth points with a hyperplane through
them form an irreducible incidence, and a general tangent
hyperplane supplies a transposition by biduality. For each
size of subset the corresponding finite cover is thus
irreducible. On a dense open the evaluation rank is constant
simultaneously on all subsets of that size. Since some subset
of size equal to the full rank is independent, every such
subset is independent. This applies to finitely many fixed
spaces at once. When $a=1$ it applies on $C$ to $T$ and to
the products of $U$, even if $R\ne0$. In particular both
$Y$ and $X^2$ are in uniform position in this case.

\section{The three degrees}
\begin{proof}[Proof of Theorem~\ref{family}]
We first note the numerical facts
\begin{equation}\label{roots}
     d<\lambda(u,d)<3d/2,\qquad
                          \lambda(u,d)\le2(d-u)-2 .
\end{equation}
Indeed $d\ge3u$, $u\ge5$ and
$2(d-u)-2-\lambda(u,d)=(d-2u-5)/2\ge0$.

\smallskip
\noindent\textit{Birational image.}
Suppose $a=1$ and put $t=\dim Y$. We have $2x\ge d+1$
by \eqref{budgeteq}, hence $x>u$ and $t>0$.
Since $X$ has full support, a general element acts injectively.
Therefore $t\le\dim XY\le N-1-d$. For every nonzero
$V\subset Y$ at most $t-\dim V$ coordinates vanish identically
on $V$ by uniform position. Lemma~\ref{eval}, applied to
$X^2$ and $V$, gives
\[
 \dim X^2 V\ge \min\{N-t+\dim V,\ \dim X^2+\dim V-1\}
                        \ge\dim V+d-1.
\]
Now $\dim XY\le 2x-1-d<2t$ since $d+1>2u$ and $t\ge x-u$.
Lemma~\ref{br:two} gives
\[
       2x-1-d\ \ge\ \dim XY\
               \ge t+(d-1)/2\ge x-u+(d-1)/2 .
\]
Thus $x\ge\lambda(u,d)$ and $n\ge1+\lambda(u,d)+r/2$.

\smallskip
\noindent\textit{Image of degree at least three.}
If $a\ge3$, the evaluations of $U$ at the $a$ points over
a general image point are proportional. Consequently
$d\le\dim X^2\le N/a$. It follows that
$n\ge1+3d/2$, which suffices by \eqref{roots}.

\smallskip
\noindent\textit{Double covers.}
Suppose $a=2$. Let $\iota$ be the involution over the
normalization of the image, of genus $p\le(n+1)/2$.
Since the ratios of any two nonzero members of $U$ are
invariant, the trace on $U$ is either zero or injective.
Indeed a nonzero anti-invariant element would make every
member anti-invariant. In the injective case the descended
map $f+f\circ\iota$ would induce a surjection onto the
entire target, by injectivity on forms. This contradicts
minimality since $p<n$. Thus $U$ is anti-invariant. Its
orthogonal complement contains the remaining anti-invariant
space $T_-$, of dimension $n-p-g$.

The evaluation of $U^2+UT_-$ on $D$ has dimension at most
$x$ because these products are invariant and the moving zeros consist
of $x$ free pairs. Its dimension is at least
$d+\dim(X\ee_D T_-)$ by \eqref{budgeteq}. Multiplication by
a general element of $X$ is injective, and the kernel estimate
in Lemma~\ref{budget} also applies to $T_-$. Hence
\[
             x\ge d+n-p-g-r/2=d+x-p-u .
\]
This gives $p\ge d-u$ and $n\ge2(d-u)-1$.
The last inequality in \eqref{roots} finishes the proof.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{genus}]
Apply Theorem~\ref{family} to $S=\Acal_g$ and use
$d=g(g-1)/2$, $u=g-1$ in the definition of $\lambda$.
\end{proof}

\begin{rem}[The small Prym example]
The free pairs in the last case cannot be treated as
independent evaluation points. For an unramified double cover
of a genus-six curve with five-dimensional Prym, the covering
genus is $11$ and the full anti-invariant space has dimension
five. The invariant products evaluated on the moving hyperplane
section see at most ten pairs, precisely $\binom52$ if the
system has no base points and the products have full required
rank. Here $p=6=d-u$ and $2(d-u)-1=11$. Extending the
birational numerical bound to this case would give the false
lower bound $13$. Dominance in dimension five and the exact
minimum are discussed in \cite{BCV}.
\end{rem}

\section{Variation of the curve with fixed quotient}

A positive-dimensional choice of curves over a single general
quotient gives another term in the bound. This refinement is
useful when the quotient occurs as the abelian part of a
semiabelian limit.

\begin{thm}\label{vert}
Use the hypotheses of Theorem~\ref{family}. Suppose an
irreducible family of genus-$n$ curves with surjections of
their Jacobians to members of $S$ dominates $S$. Let $k$
be the dimension of the image in curve moduli of a general
fibre of the map to $S$. Then
\begin{equation}\label{vertical}
 n\ge\min\{1+\lambda(u,d)+k/2,\ 1+3d/2,\
                  2(d-u)-1,\ 1+2\lambda(u,d)\}.
\end{equation}
\end{thm}
\begin{proof}
The variation and moving-divisor lemmas apply to this family
without minimality. At a general parameter the vertical
differentials span a space of dimension $k$ of Kodaira--Spencer
classes. Indeed on a smooth fine-level open the moduli map
has this rank on the general fibre by generic smoothness.
They kill the products $U^2$ as well as $UT$ since the quotient
is fixed infinitesimally in these directions. Thus
\[
     \dim U H\le 3n-3-k,\qquad
     \dim(X^2+XY)=\dim U H-n\le2n-3-k.
\]
The second equality uses the full kernel $\alpha H$ from
Lemma~\ref{budget}. On putting $x'=n-1-\max(r,k)/2$ we
have $\dim XY\le2x'-1-d$ and $\dim Y\ge x'-u$.
In the birational case the same proof, still on all $N$
coordinates, gives $x'\ge\lambda(u,d)$. In detail, the inequality
$N-t\ge d-1$ holds since $N\ge2x'$ and
$t\le\dim XY\le2x'-1-d$. The expansion for every $V$
therefore still holds and $\dim XY<2t$, so
Lemma~\ref{br:two} applies.

Degrees at least three give the second term as before.
In degree two either the argument with the anti-invariant
space applies, or by the trace dichotomy $f+f\circ\iota$ descends
and induces a surjection from the Jacobian of a curve of genus at most $(n+1)/2$. Theorem~\ref{family}
applied to the very general quotient in the latter case
gives the fourth term.
\end{proof}

In particular the first term of \eqref{vertical} does not
require base point freeness. Replacing $r$ by $\max(r,k)$
keeps the actual evaluation space and its support unchanged.
Counting both $r$ and $k$ additively would require additional
independence between the two sets of constraints.

\section{The residue pairing and the full moduli space}

We sharpen the lower order term over the full moduli space.

\begin{thm}\label{br:residue}
For every $g\ge6$,
\[
             \gamma(g)\ge
             \left\lceil\frac{3g^2-3g+2}{4}\right\rceil .
\]
\end{thm}

\subsection{A matrix lemma}
For later use we give the calculation with a multiplicity
space. The one-copy case has $\dim M=1$.
\begin{lem}\label{br:tensoriso}
Let $D$ be a vector space of dimension $d\ge3$, let $M$
carry a nondegenerate symmetric form, and put $V=D\otimes M$.
Choose orthonormal coordinates on $M$ over $\C$.
Let $Z$ parametrize linearly maps
\[
     L_z:V\longrightarrow V\oplus V^\vee,\qquad
     L_z x=(A_z x,(S_z\otimes I)x),
\]
where $z\mapsto S_z$ surjects onto $\Sym^2D^\vee$.
Give $V\oplus V^\vee$ its symmetric form pairing
the two summands. Suppose that $\langle L_z x,L_w y\rangle$
is symmetric in $x,y$ for every $z,w$. Then
\[
               A_z=I\otimes T_z+P(S_z\otimes I)
\]
for a linear family of symmetric endomorphisms $T_z$ of
$M$ and a fixed skew map $P:V^\vee\to V$.
\end{lem}
\begin{proof}
Write $S$ also for $S\otimes I$. The identity is
\[
          A_z^{\mathsf t}S_w-S_w A_z
                         = A_w^{\mathsf t}S_z-S_z A_w.
\]
For $S_z=0$ the matrix $A_z$ is symmetric and commutes
with all $S_w$, hence has the required form. Choose a
linear splitting of the surjection, and write $A(\alpha)$
for the matrix associated with the lift of $\alpha^2$.
Let $A_{ij}(\alpha)$ be its blocks on $D$ in the basis of $M$.
For independent covectors $\alpha,\beta$ the block identity is
\[
\begin{aligned}
  (A_{ji}(\alpha)^{\mathsf t}\beta)\otimes\beta
            -\beta\otimes(A_{ij}(\alpha)^{\mathsf t}\beta)
       &=(A_{ji}(\beta)^{\mathsf t}\alpha)\otimes\alpha\\
       &\quad-\alpha\otimes(A_{ij}(\beta)^{\mathsf t}\alpha).
\end{aligned}
\]
Projecting one factor modulo $\langle\alpha,\beta\rangle$
shows that each $A_{ij}(\alpha)^{\mathsf t}$ sends $\beta$
into this plane. It therefore preserves the line of $\alpha$
by intersecting all such planes, and acts by scalars on the
quotient. Consequently
\[
                 A_{ij}(\alpha)=c_{ij}(\alpha)I
                                  +(P_{ij}\alpha)\alpha^{\mathsf t}
\]
with $P_{ij}$ linear. To see linearity, each off-diagonal
entry in row $r$ and column $s$ is a quadratic polynomial
vanishing for $\alpha_s=0$. Dividing by $\alpha_s$ gives
the $r$th coordinate of the vector coefficient on a dense
open. The resulting identity holds everywhere by polynomial
continuation. Comparing $\beta\otimes\beta$ and
$\alpha\otimes\beta$ in the block identity gives
$c_{ij}=c_{ji}$ and $P_{ij}=-P_{ji}^{\mathsf t}$.
Since squares span $\Sym^2D^\vee$, this proves the lemma.
\end{proof}

We also record a uniform-position observation. Suppose $X_0$
has full support in $\C^N$, that $X_0^2$ is in uniform
position of dimension at least $\delta$, and that $Z$ is
in uniform position of dimension $z$. For $Z_1\subset Z$
of dimension $z_1\ge(\delta-1)/2$, we have
\begin{equation}\label{br:reverse}
   \dim X_0 Z_1
        \ \ge\ z_1+\tfrac12\min\{\delta-1,N-z\}.
\end{equation}
Indeed a nonzero $V'\subset Z_1$ has at least
$N-z+\dim V'$ coordinates in its support. Apply
Lemma~\ref{eval} to $X_0^2,V'$, then Lemma~\ref{br:two}.

\subsection{Evaluation with the residue pairing}
\begin{proof}[Proof of Theorem~\ref{br:residue}]
Set $d=\binom g2$ and keep the notation of the moving-divisor
argument. The case of degree at least three was proved above.

\smallskip
\noindent\textit{Birational moving system.}
Use the nondegenerate diagonal pairing on $\C^N$ whose weights
are the residue coefficients of Lemma~\ref{budget}.
Put $W=\ee_D H=X+Y$. Since $\dim (X^2+XY)/XY\ge d=\dim\Sym^2 X$,
the space $X^2$ has dimension $d$ and intersects $XY$ trivially.
In particular $X\cap Y=0$. We have
\[
        X\subset W^\perp\subset W,\qquad
        W^\perp=\ee_D H^0(K_C-R).
\]
Indeed products with a form vanishing on $R$ give the residue
relation. The space on the right has dimension
$n-r+h^0(\mathcal O_C(R))-2=N-\dim W$ by Riemann--Roch,
since its evaluation kernel is spanned by $\alpha$.

Let $t=\dim Y$ and $Y_0=Y\cap W^\perp$.
Since $W^\perp$ contains $X$ and $X\perp Y$, we have
$W^\perp=X\oplus Y_0$ and $Y_0=Y\cap Y^\perp$.
Thus $Y^\perp/Y_0$ is nondegenerate of dimension $2u$ with
maximal isotropic subspace $X$. Identify this space with
$X\oplus X^\vee$ by choosing an isotropic complement.
Put $Z=(XY)^\perp$. For $z\in Z$, multiplication by $z$
sends $X$ into $Y^\perp$. Its projection $L_z$ to the quotient
has second component
\[
                        M_z(x,y)=\langle z,xy\rangle .
\]
These components range over $\Sym^2 X^\vee$ by the independence
of $X^2$ modulo $XY$. Since
$\langle zx,wy\rangle=\langle zy,wx\rangle$,
Lemma~\ref{br:tensoriso} with $\dim M=1$ applies. In its
notation $A_z=\ell(z)I+P M_z$, where $\ell$ is linear.
Let $Z'=\ker\ell\subset Z$. For these $z$ all the projected
images lie in the same isotropic graph of $P$.
Then $XZ'$ is totally isotropic in $\C^N$, as the quotient
pairing was by the radical. Consequently
\[
             \dim XZ'\le x,\qquad
             \dim Z'\ge N-\dim XY-1\ge d .
\]

The space $XY$ is in uniform position by hyperplane monodromy
applied to $UT$, hence its orthogonal complement $Z$ is also
in uniform position. The two-step bound from the birational case gives
$\dim XY\ge t+(d-1)/2\ge d-1$. Indeed
$t\ge x-u$ and $x\ge(3d+1-2u)/2$. Therefore every nonzero
$V\subset Z'$ has support at least
$N-\dim Z+\dim V\ge d-1+\dim V$.
Apply Lemma~\ref{eval} to $X^2,V$ and then
Lemma~\ref{br:two} to $X,Z'$ to obtain
\[
           x\ge\dim XZ'\ge\dim Z'+(d-1)/2\ge(3d-1)/2 .
\]
In particular $n\ge(3d+1)/2$.

\smallskip
\noindent\textit{Double covers.}
As before $U$ is anti-invariant and $p\le(n+1)/2$ is the
quotient genus. On the quotient the anti-invariant space
is $H^0(L)$, where $L=K_{C'}\otimes\eta$ has degree $n-1$
and $\eta^2$ is the branch line bundle. Write $R'$ for the
base divisor of $U$ on this quotient and put $r'=\deg R'$.
The moving zeros there have length $x=n-1-r'\ge d$.
The moving system is birational on the quotient.
For the evaluation $Y_-$ of the remaining anti-invariant
space, put $t_-=\dim Y_-$. Then
\[
            t_-\ge n-p-g+1-h^0(\mathcal O_{C'}(R')).
\]
If $R'$ is nonspecial this gives $t_-\ge n-g-r'=x+1-g>0$.
The product bound on the quotient then gives
$x\ge d+u+t_--1$, impossible in the nonspecial case.
Here the saturation alternative is excluded by the same
budget, and $Y_-$ has full support by uniform position.

If $R'$ is special, Clifford gives
$t_-\ge n-p-g-r'/2\ge x/2-g>0$ since $d>2g$.
Using the same product bound yields
\[
          n-1-r'=x\ge d+u+t_--1
                        \ge d+n-p-2-r'/2 .
\]
Thus $p\ge d-1+r'/2$ and
$n\ge2d-3+r'\ge (3d+1)/2$. This proves the theorem.
\end{proof}

\section{One toric direction and a fixed quotient}\label{s:repeated}

We recall two geometric facts and specify how the projections
are chosen in a degeneration. For a fixed list of dimensions
one may work on finite levels, choose polarization types for
the auxiliary factors, and parametrize all the isogenies and
maps by their graphs. This gives countably many finite-type
incidences over a countable field of definition. An incidence
over a very general input can therefore be retained on a
component dominant over the space of inputs. We pass to
dense smooth opens and finite base changes as needed, keeping
the homomorphisms. In particular the horizontal tangent
calculation and the vertical dimension of variation are
computed on the same dominating family.

\begin{lem}[One toric direction]\label{one}
Suppose \eqref{many} holds for a very general $A$ in dimension
$g=b+1$ with $b\ge3$. Degenerate in one toric direction
with abelian part $B$ and extension parameter $z\in B$,
jointly very general. Write $J(C_v)\sim B^{j_v}\times F_v$
for the normalization components carrying $B$, with
multiplicities $j_v>0$ maximal. We call these components
carriers of $B$. Then for some $e\ge0$
\[
            \sum_v j_v=l+e,\qquad
                         eb+\sum_v\dim F_v\le\dim F .
\]
The original copies specify an $l$-dimensional rational
subspace of the terminal multiplicity space of dimension
$l+e$. Given $t$ independent vectors of this original
subspace, the dual projection on the abelian parts has
components $\psi_v:J(C_v)\to B^t$. After common scaling,
there is a simultaneous equation
\begin{equation}\label{difference}
                \sum_v\psi_v([P_v-Q_v])=a z,\qquad
                      0\ne a\in\Z^t .
\end{equation}
Equal points are allowed on components with zero
contribution. If the dual projection is supported on just
one component, that component varies in at least $b-2$
dimensions in curve moduli at fixed $B$.
\end{lem}
\begin{proof}
The rank-one boundary is the universal Kummer family
\cite{GZ}. The extension parameter in $B^\vee=B$ can be
lifted after a finite choice. Take the geometric generic
point of this boundary over a countable field of definition,
and extend the valuation to the auxiliary generic data.
Here one may first cut the dominant parameter space down
to a generically finite cover, then take a finite extension
of the fraction field. Apply stable reduction for the curve
and semiabelian reduction for the complement. The isogeny
and a quasi-inverse extend to identity components of the
N\'eron models and their compositions are still multiplication
by the same integer \cite{BLR,DM}. Thus both the toric and
the abelian parts are isogenous, and passage to abelian
parts gives the product of the normalization Jacobians.
One may embed the resulting residue data into $\C$.
The integer $e$ is the multiplicity of $B$ in the abelian
part of the original complement. Complete reducibility
and $\End^0 B=\Q$ give the displayed dimension assertions
and the specified subspace. Its vectors are obtained by
rational linear combinations of the original injections.

For precision about the projection, extensions by a torus
with character group $\Lambda$ are classified by a class
map from $\Lambda$ to the dual of the abelian part.
The selected injection from the original power has a
quasi-retraction. On toric parts its character map is
therefore onto $\Q^t$ after tensoring with $\Q$.
Functoriality of extensions says that projecting the class
map by the dual abelian injection gives the specified
vector of multiples of $z$ on each character.
For a generalized Jacobian the character group is graph
homology. A simple circuit contributes at most one
difference on each component, by the description of the
class map in \cite[Lemma~2.12]{DFS}. Simple circuits span,
so one of them gives a nonzero vector of coefficients.
Identify the dual of the abelian part by the product of the
canonical polarizations of the normalization Jacobians.
Clearing denominators and torsion gives \eqref{difference}.
The argument retains the dual of the \emph{original}
injection even when $e>0$.

Retain the equation with its integral coefficients in the
countable incidences above. The image at fixed general $B$
must cover an open of the $z$-space for a suitable component.
At fixed curves the homomorphisms have countably many
possibilities and each point pair gives at most two further
parameters. A nonzero coordinate of $a$ determines $z$
up to finite division. The dimension assertion follows by
the fibre dimension theorem, since countably many
constructible subsets of smaller dimension cannot cover
a complex variety.
\end{proof}

This argument also works with other mutually nonisogenous
very general factors held fixed. Take the generic point of
the product of the indicated boundary with the other moduli
spaces, retaining their good reduction. They have no map
to the very general $B$. In particular the variation just
obtained is over the full fixed tuple.

\begin{lem}[Fixed quotient]\label{lem:xiao}
Suppose a family of curves of genus $n\ge2$ has positive
variation in curve moduli and their Jacobians surject onto
a fixed abelian variety of dimension $a$. Then
$6a\le5n+1$.
\end{lem}
\begin{proof}
Retain the maps and take a curve in the parameter space
on which the moduli vary. After a finite base change choose
a section and take a relatively minimal fibred surface with
the given general fibre. The induced maps of curves to
the abelian variety give a rational map of the surface,
extending on a smooth projective model by the extension
theorem for maps to abelian varieties. The pulled-back
one-forms are independent modulo forms from the base,
by restriction to a general fibre. Thus relative irregularity
is at least $a$, and Xiao's inequality \cite{Xiao} gives
the claim.
\end{proof}

\section{Complements of dimension smaller than the original factor}

\begin{thm}\label{br:nosmall}
Let $g\ge5$ and let $A$ be a very general principally polarized
complex abelian variety of dimension $g$. If
$J(C)\sim A^l\times D_0$ for a smooth connected projective curve
$C$ and any $l\ge1$, then $\dim D_0\ge g$.
The starting dimension is sharp because $\gamma(4)=7$.
\end{thm}

We first give the two ingredients used to exclude equality.

\begin{lem}[Variation with fixed target]\label{br:torsion}
Consider a family of maps $f:C\to F$ birational onto their images
and generating a fixed abelian variety $F$ of dimension $a\ge2$.
Suppose the source curves have genus $n\ge2$ and vary in
$k$ dimensions in curve moduli. Write $H=H^0(K_C)$ and
$U=f^*H^0(F,\Omega_F^1)$, with base divisor $R$ of degree $r$.
At a general parameter,
\[
                         \dim UH\le 3n-3-k-r .
\]
\end{lem}
\begin{proof}
Take a smooth $k$-dimensional slice mapping generically finitely to
curve moduli, and adjoin all translations by $F$. The resulting
family maps generically finitely to the Hilbert scheme of $F$.
Indeed the image curve determines its normalization, and the
translation stabilizer is finite since a positive-dimensional
stabilizer would make the curve a translate of an elliptic curve.
Here one shrinks the base so that the scheme-theoretic images
form a flat family of integral curves, using generic flatness
and the birationality of the maps. In characteristic zero
the differential to the Hilbert scheme is injective at a
general parameter.

The exact sequence
\[
 0\longrightarrow T_C\longrightarrow\mathcal O_C\otimes T_0F
  \longrightarrow N_f\longrightarrow0
\]
has $\operatorname{length}(\operatorname{tors}N_f)=r$ by the
local description of the common zero divisor of the differentials.
The family with translations gives $k+a$ independent sections
of $N_f$ modulo torsion. Indeed an infinitesimal deformation of
the map and source gives a normal section by local lifting of
the parameter vector and reduction modulo $T_C$. If this section
is torsion, the derivative of the image in the Hilbert scheme
vanishes on the dense open where the map is an embedding. It then
vanishes everywhere since
$\mathcal Hom(\mathcal I_Z,\mathcal O_Z)$ is torsion free on
the integral image $Z$. Consequently $h^0(N_f)\ge k+a+r$.
The connecting map to $H^1(T_C)$ has kernel of dimension $a$
and image the annihilator of $UH$ by Serre duality.
\end{proof}

\begin{lem}[Three column spaces]\label{br:hankel}
Let $S_d=H^0(\PP^1,\mathcal O(d))$. Suppose $p\le q$ and
$p-1\ge 2j$ with $j>0$. Three bilinear forms of rank $j$
on $S_{p-1}\times S_{q-1}$, each factoring through polynomial
multiplication, cannot have pairwise disjoint column spaces
in $S_{p-1}^\vee$ with the third contained in the sum of the
first two.
\end{lem}
\begin{proof}
For each defining functional $L$ on $S_D$, $D=p+q-2$, put
$I_e=\{h\in S_e:L(h S_{D-e})=0\}$. The numbers
$h_e=e+1-\dim I_e$ are symmetric about $D/2$.
As soon as $I_e\ne0$, one has
$\dim I_{e+1}\ge\dim S_1 I_e\ge\dim I_e+1$.
The last inequality follows by taking leading monomials.
Thus $h_e$ is nonincreasing after the first relation.
If the first relation has degree $m$, then $m\le p-1$ since
$h_{p-1}=j<p$. Symmetry and $h_{m-1}=m$ show that
$h_{p-1}=m$, hence $m=j$. It follows by dimensions that
$I_{p-1}=h S_{p-1-j}$ for a form $h$ of degree $j$.

The column space is the annihilator of $I_{p-1}$.
Pairwise trivial intersections imply that the three forms
$h_1,h_2,h_3$ are pairwise coprime, since a common zero gives
a common evaluation functional. The asserted containment would
imply
\[
          h_1 h_2 S_{p-1-2j}\subset h_3 S_{p-1-j},
\]
forcing $h_3\mid h_1 h_2$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{br:nosmall}]
Suppose $h=\dim D_0\le b=g-1$, where $b\ge4$.
In Lemma~\ref{one} one has $e=0$. Otherwise all the
carriers would have zero complementary dimension, contrary
to \cite[Theorem~1.2]{DFS} in dimension $b\ge4$. Thus the
old multiplicity space is the entire terminal one.
Choose any normalization component carrying the very general
$b$-fold $B$. For the rest of the proof denote this component
by $C$, its genus by $n$ and its multiplicity by $j$. Thus
\[
           J(C)\sim B^j\times D,\qquad n=bj+s,\qquad s\le b .
\]
Choose the $j$ original vectors supported on this summand
and take the full dual projection $f:C\to B^j$.
In the circuit argument of Lemma~\ref{one} all $j$ coordinate
differences on this component come from the same pair of marked
points. After clearing denominators and torsion simultaneously,
and multiplying the projection by an integer, we have
\[
              f(P)-f(Q)=(a_1 z,\ldots,a_j z)
\]
with $a\in\Z^j$ nonzero and $z$ very general in $B$.
Indeed take a circuit nonzero on one coordinate and apply the
full class map to it. As in Lemma~\ref{one}, keep these data in
an irreducible family dominating the universal abelian variety.
Fix a very general $B$ and choose a fibre component
dominating the $z$-space, through a point where the
differential to the moduli of $B$ is surjective. This is
possible since that condition holds on a dense open of
the total family and the image of the open still contains a
dense open of the universal abelian variety. Restrict further
so that the degree of the moving linear system is constant.
If it has degree two, normalize the relative image generically
and spread the unique involution on the covering curve over a
dense open after generically finite base change. These choices
can be made on the total family before taking the fibre. Let $k$ be its dimension of variation in curve
moduli. We already have $k\ge b-2$.

\smallskip
\noindent\textit{One copy.}
If $j=1$ and $b\ge5$, then $n\le2b<\gamma(b)$.
If $b=4$, we have $7\le n\le8$, $k\ge2$, $u=3$ and $d=6$.
The moving-divisor and variation lemmas apply in these dimensions.
For a birational moving system, $x'=n-1-\max(r,k)/2\le6$.
We have $2x'\ge7$ and $t\ge x'-3>0$, so that
$\dim XY\le2x'-7<2t$. Lemma~\ref{br:two} with $D=5$
gives $x'\ge13/2$, a contradiction. Degree at least three would
give $2n-2\ge3d=18$.

In degree two the map to $B$ is anti-invariant up to translation
because the quotient genus $p\le4$ is less than $\gamma(4)$.
As before $p\ge d-u=3$. The invariant quadratic differentials
have dimension $2n-p-1$ by Riemann--Roch on the quotient, since
they are the quadratic differentials allowed simple poles along
the branch divisor. The vertical tangent space consists of
invariant classes. Indeed the involution persists over the base, so functoriality
of the Kodaira--Spencer map puts the image in its fixed part. All vertical Kodaira--Spencer classes
pair to zero with $UH$ since the quotient is fixed.
Thus $k+10\le2n-p-1$ by Lemma~\ref{variation}. This leaves only
$n=8,p=3$. Then the remaining anti-invariant space has
dimension one, so its products with $U$ give four further
independent invariant directions modulo the ten already counted,
which is impossible.

\smallskip
\noindent\textit{At least two copies.}
Now $j\ge2$. A rank-$(j-1)$ integral matrix killing $a$ gives
a map $C\to B^{j-1}$ identifying $P,Q$. This map is birational
onto its image. Otherwise for $j=2$ one has
$n\ge2\gamma(b)-1>3b$ since $b\ge4$.
For $j\ge3$ the normalization of the image has genus at least
$(j-1)b+1$ by \cite{DFS}, so
$n\ge2(j-1)b+1>(j+1)b$. For a fixed curve there are
countably many choices of homomorphisms, and each such
birational map identifies only finitely many pairs of distinct
points. The pairs in question are distinct as $z$ is nontorsion.
Consequently $z$ has at most countably many possibilities
at a fixed curve, and the fibre dimension theorem gives
\[
                              k\ge b .
\]
In particular $f$ itself is birational onto its image.

Write $U=f^*H^0(B^j,\Omega^1)$, $a_0=bj$,
$E=H^0(B,\Omega_B^1)$ and $M=\C^j$, so $U=E\otimes M$.
For every $v\in E^\vee$ the variation of $B$ yields a functional
on $UH$ whose pairing on $U\times U$ is
\begin{equation}\label{br:theta}
                         v^2\otimes q_M
\end{equation}
and whose pairing on $U\times U^\perp$ is zero.
Indeed the polarized rational subvariation is the direct
sum of $j$ copies of $H^1(B)$ with polarization given by a
fixed nondegenerate symmetric form $q_M$ on the multiplicity
space, since $\End^0 B=\Q$. The derivative of $B$ ranges over
all symmetric forms on $E$ by dominance. This is the same
period differential argument as in Lemma~\ref{variation}.

\smallskip
\noindent\textit{Degree of the moving system of $U$.}
Suppose first it has degree at least three over its image.
Then $2n-2\ge3(a_0-1)$, impossible for $j\ge3$.
For $j=2,b\ge5$ take one projection to $B$. Its moving
system still factors through that of $U$, so the budget for
one copy gives $2n-2\ge3\binom b2>6b-2$.
For $j=2,b=4$ we must have $n=12$, degree three and image
of degree seven in $\PP^7$, necessarily a rational normal
curve. In that case $U$ identifies with $S_7$ up to a common
factor, and all forms \eqref{br:theta} factor through
multiplication of binary forms. The three forms associated to
independent $v,w$ and to $v+w$ have column spaces
$v\otimes M^\vee$, $w\otimes M^\vee$ and
$(v+w)\otimes M^\vee$, contradicting Lemma~\ref{br:hankel}.

If the degree is two, write $\iota$ for the involution and
$p$ for the quotient genus. All ratios of members of $U$
are invariant. Since $2a_0>n$, $U\cap\iota^*U$ contains
a nonzero eigenvector of $\iota$. The ratios show that
$\iota$ acts on all of $U$ by this same sign, necessarily
negative since $a_0>(n+1)/2$. In particular $p\le s$.
Applying the paired-point argument to a single copy of $B$
gives $p\ge\binom b2-(b-1)>0$, using only anti-invariance.
Here the moving divisor of a general differential from that
copy is a union of free pairs even if its moving system
factors further.

Let $H_-$ be the anti-invariant space of dimension $n-p$.
We claim $\dim U H_-\ge a_0+n-p$. In fact, on the quotient
both spaces are sections of the anti-invariant canonical
summand, and the moving system of $U$ is birational.
Its image is nonrational and nondegenerate in $\PP^{a_0-1}$,
so its degree is at least $a_0$. On a general hyperplane
section the evaluation of $U$ has rank $a_0-1$ and is in
uniform position. By Lemma~\ref{eval} the products $U^2$
have evaluation rank at least $a_0$. The products of the
chosen hyperplane section with $H_-$ give another $n-p$
dimensions in the kernel. This proves the claim.
As in the one-copy case the vertical classes are invariant
and annihilate these products, hence
$k+a_0+n-p\le2n-p-1$, or $k\le s-1<b$.

\smallskip
\noindent\textit{Birational moving system.}
Put $r=\deg R$ for the base divisor of $U$ and
$h_R=h^0(\mathcal O_C(R))$. On the moving zero divisor
of a general member let $X,W$ be the evaluations of $U,H$,
of dimensions $a_0-1,n-h_R$. The kernel on $UH$ has
dimension $n$, and Lemma~\ref{br:torsion} gives
\[
              \dim XW\le2n-3-k-r<2n-2-r .
\]
Uniform position and Lemma~\ref{eval} therefore give
\[
     a_0+n-2-h_R\le\dim XW,\qquad
                         k\le s-1-r+h_R .
\]
Since $h_R\le1+r/2$ and $b\le k$, $s\le b$, it follows that
$k=s=b$, $r=0$ and equality holds in the product bound.

We may repeat this argument with a general differential
$\alpha$ in $E\otimes M_0$ for a suitable two-dimensional
subspace $M_0\subset M$. This system still has no base
points and is birational. To see this, project the image
curve in $\PP(E^\vee\otimes M^\vee)$ by restriction to
$M_0$. For a nonzero tensor of rank $e$, the condition that
it vanish on $M_0$ has codimension $2e$ in the Grassmannian,
or is empty. Thus a general projection is defined everywhere
on the curve. For coincidences, pairs of distinct image
points and a point on their joining line form an irreducible
three-dimensional incidence. The rank-one locus in it has
dimension at most two. Otherwise every joining line would
consist of rank-one tensors. This would put the curve in the Segre
variety, with any two general points in a common ruling.
By irreducibility one factor of the Segre map would be
constant, contradicting nondegeneracy.
Consequently a general projection has at most finitely many
coincident pairs, by the same codimension estimate.
This also covers $j=2$ when the projection is the identity.

Uniform position now applies to the evaluations of the
\emph{full} spaces $U,H$ on the zeros of $\alpha$.
We have $\dim X=p_0=a_0-1$, $\dim W=q_0=n-1$,
\[
     \dim XW=p_0+q_0-1\le (2n-2)-2 .
\]
We give the critical-pair argument in the spirit of Mirandola and Z\'emor
\cite[Theorem~4.2]{MZ} in this case. Uniform position also
holds for $XW$, the evaluation of the fixed space $UH$.
Retain just $p_0+q_0+1$ coordinates. This is injective on
all three spaces and preserves their ranks and multiplication.
The orthogonal complement of $XW$ for the coordinate pairing
has dimension two and is in uniform position. Choose a basis
$\beta,\beta z$ with all coordinates nonzero. The coordinates
of $z$ are pairwise distinct. Since $\beta(X+zX)$ annihilates
$W$, one has $\dim(X+zX)\le p_0+1$, and similarly for $W$.

For either space $L=X,W$ of dimension $e$ the intersections
$L_i=\bigcap_{a=0}^i z^{-a}L$ drop by at most one dimension
per step. Indeed multiplication by $z$ injects
$L_i/L_{i+1}$ into $L_{i-1}/L_i$ for $i\ge1$.
Each drop is strict while $L_i\ne0$, as otherwise $L$
contains a nonzero invariant subspace for a diagonal matrix
with distinct entries, hence a coordinate vector.
For $0\ne w\in L_{e-1}$, the vectors
$w,zw,\ldots,z^{e-1}w$ are independent for the same reason.
They span $L$ and $w$ has no zero coordinate.
Thus, up to coordinate scalings, the two spaces are evaluations
of $S_{p_0-1}$ and $S_{q_0-1}$ on common points, with products
induced by polynomial multiplication.

Choose independent $v,w\in E^\vee$ annihilating the at most
two $E$-components of $\alpha$, possible since $b\ge4$.
For $v,w,v+w$ the functionals \eqref{br:theta} kill
$\alpha H$, so descend to $XW$. Their pairings on $X\times W$
still have rank $j$ with column spaces
$v\otimes M^\vee$, $w\otimes M^\vee$ and
$(v+w)\otimes M^\vee$ inside $(U/\C\alpha)^\vee$.
These spaces contradict Lemma~\ref{br:hankel} since
$p_0-1=bj-2\ge2j$. This finishes the proof.
\end{proof}

\section{The three-quarter bound for arbitrary powers}
\label{br:threequarters}

We first give a uniform estimate with a larger linear error.
Corollary~\ref{br:sharppower} below will improve this error.

\begin{thm}\label{br:threepower}
For $g\ge81$, a very general principally polarized complex
$g$-fold $A$ satisfies, simultaneously for all $l\ge1$,
\[
     J(C)\sim A^l\times D_0
         \quad\Longrightarrow\quad
       \dim D_0\ \ge\
           \left\lceil\frac34(g-1)^2-21(g-1)\right\rceil .
\]
In particular the lower bound is $3g^2/4-O(g)$ independently
of $l$.
\end{thm}

\subsection{A carrier varying over a fixed target}

\begin{prop}\label{br:cost}
Let $b\ge80$ and let a family of curves $C$ with
$J(C)\sim B^j\times D_1$, $j\ge1$, dominate $\Acal_b$ via
the $b$-fold $B$. Write $s=\dim D_1$, $n=bj+s$. If the
variation in curve moduli over a fixed general $B$ has
dimension $k>0$, then
\[
                         s\ge 3b^2/4-21b.
\]
\end{prop}
\begin{proof}
Suppose the conclusion is false. Put $a_0=bj$,
$H=H^0(K_C)$, $E=H^0(B,\Omega^1)$, $M=\C^j$ and let
$U=E\otimes M\subset H$ be the system of the projection
$f:C\to B^j$. Write $T=U^\perp$ for the Hodge complement.
The case $j=1$ is excluded by Corollary~\ref{genus}.
Also $a_0\le5s+1$ by Lemma~\ref{lem:xiao}, so $2\le j\le4b$.
The curve map $f$ is birational onto its image.
Otherwise the normalization would have genus
$m\ge\max(a_0,\gamma(b))$, giving $s\ge2m-1-a_0
\ge\gamma(b)-1$.

Let $a$ be the degree of the moving system of $U$ over the
normalization of its image, of genus $p$ and hyperplane
degree $m$. For $a\ge2$,
\[
                         p\ge p_0=\binom b2-b+1.
\]
Indeed the moving system for a single copy factors through
this normalization. On its own normalized image of genus
$p_1$ let $L$ be its hyperplane bundle of degree $m_1$.
The full pullback system multiplied by the fixed divisor
section contains the single-copy space. Its intersection
with that space's Hodge complement has dimension $h^0(L)-b$
and evaluates injectively on the moving zeros of the
single-copy differential, as the kernel on the full pullback
is spanned by that differential alone. Its products with
the single-copy space therefore give at least $h^0(L)-b$
dimensions there. Lemma~\ref{budget} adds $\binom b2$
independent dimensions. All these products evaluate with
proportional values over each image point. Thus
\[
            m_1\ge\binom b2+h^0(L)-b
                     \ge\binom b2+m_1+1-p_1-b.
\]
It follows that $p\ge p_1\ge p_0$.

If $a\ge3$, Clifford and Riemann--Roch give
$m\ge\min(2a_0-2,a_0+p-1)$. For $a_0\le p$, the
Riemann--Hurwitz inequality $n\ge a(p-1)+1$ gives
$s\ge2p-2$. For $a_0>p$, the inequality
$2n-2\ge a(a_0+p-1)$ gives the same lower bound.
Both contradict our assumption on $s$.

If $a=2$ with involution $\iota$, the trace on $U$ is
either zero or injective, since the ratios of all its
differentials are invariant. If injective, $p\ge a_0$
and the descended map $f+f\circ\iota$ generates $B^j$.
Thus $p\ge\gamma(b)$ and $s\ge p-1$, again impossible.
In degree two we may therefore suppose that $U$ is
anti-invariant.

\smallskip
\noindent\textit{The common horizontal functionals.}
In both remaining cases choose a general nondegenerate
two-plane $M_0\subset M$ and a general
$\alpha\in E\otimes M_0$. As in the projection argument
of Theorem~\ref{br:nosmall}, this subsystem has the same
fixed divisor and is birational on the normalized moving
image. Indeed the argument with secants in the Segre space
applies to that nondegenerate image independently of the
degree of the original map. Write $E_\alpha\subset E$ for
the span of the two components of $\alpha$,
\[
     D=E/E_\alpha,\quad d=b-2,\quad
     V=D\otimes M,\qquad \delta=\dim\Sym^2D=\binom{b-1}2 .
\]
Choose a general linear complement $E'$ of $E_\alpha$
in $E$ and identify it with $D$.

In degree one evaluate $U,H$ on the moving zeros of
$\alpha$, writing $X,W$ for the evaluations. In degree
two do the same on the quotient, replacing $H$ by $H_-$,
the anti-invariant space, which is a space of sections
of a line bundle on the quotient. The number of evaluation
points in either case is denoted by $N$. In both cases write
$X_0$ for the evaluation of $E'\otimes M_0$.
For every $S\in\Sym^2D^\vee$ there is a functional on
$XW$ with pairing
\begin{equation}\label{br:allowed}
      (x,y)\longmapsto (S\otimes I)(\pi(x),\pi(y)),\qquad
      \pi:W\longrightarrow V ,
\end{equation}
where $\pi$ projects to $U$ along $T$ and reduces modulo
$E_\alpha\otimes M$. Indeed the variation of $B$ gives
the stated pairing on $U\times H$ by the period differential
as in \eqref{br:theta}, with orthonormal coordinates on
the multiplicity space. It kills the kernel $\alpha H$
of product evaluation, respectively $\alpha H_-$ downstairs.
This last kernel follows by division by $\alpha$ on the
quotient, using the common fixed divisor there.
The map $\pi$ is well-defined on evaluations, since any
differential with zero evaluation pairs to zero with
all of $U$ under every displayed form, forcing its
$V$-projection to vanish. The restriction of $\pi$ to
the evaluation of $E'\otimes M$ is an isomorphism to $V$.

Let $Z\subset\C^N$ be the inverse image of the space
of functionals \eqref{br:allowed} under the restriction
map to $(XW)^\vee$, using any nondegenerate diagonal pairing.
Thus
\[
            z=\dim Z=N-\dim XW+\delta,\qquad
                              \dim X_0^2\ge\delta ,
\]
the latter by restricting to a nonisotropic member of $M_0$.
Both $X_0^2$ and $Z$ are in uniform position, and $X_0$ has
full support. In fact the ordered subsets of the hyperplane
section have transitive monodromy for the chosen subsystem.
The spaces whose ranks we test are defined algebraically
on this parameter space before ordering the points, so the
same simultaneous rank argument as in the uniform-position
lemma applies. This remains true for $E'$ varying with
 $\alpha$, since adding a choice of complement is an affine bundle
and preserves the irreducibility of the covers of ordered
subsets. For $Z$ one may test its annihilator, the kernel
in $XW$ of the quotient dual to \eqref{br:allowed}.
This kernel is defined using multiplication, evaluation,
and the algebraic subspace $E_\alpha$ with the decomposition
of $H$ fixed on the curve. Passing to the dual code and
changing the diagonal weights preserve uniform position.

\smallskip
\noindent\textit{Birational moving system.}
Write $R$ for the fixed divisor, $v=\deg R$,
$h_R=h^0(\mathcal O_C(R))$ and $N=2n-2-v$.
Lemma~\ref{br:torsion} gives
\[
               \dim XW\le2n-3-k-v,\qquad z\ge\delta+1+k.
\]
Use the residue pairing of Lemma~\ref{budget}. Then
\[
       X\subset W^\perp=\ee H^0(K_C-R)\subset W ,
\]
where the evaluation here is on the moving zeros.
Indeed the residue theorem gives the inclusion in $W^\perp$,
and the evaluation on $H^0(K_C-R)$ has kernel spanned by
$\alpha$, hence dimension $n-v+h_R-2=N-\dim W$.

Put $J=\ker(\pi:W\to V)$ and $J_0=J\cap W^\perp$.
Since $W=X+J$ and $X\subset W^\perp$, the radical of $J$
is $J_0$. We have
\[
    \dim J_0=\dim W^\perp-dj\le N/2-dj,\qquad
                        \dim J^\perp/J_0=2dj .
\]
The latter nondegenerate space has maximal isotropic subspace
$W^\perp/J_0=V$ under $\pi$. Choose an isotropic complement
and identify the space with $V\oplus V^\vee$.
For $z'\in Z$, multiplication by $z'$ sends $X$ into
$J^\perp$ by \eqref{br:allowed}. Restrict it to the lift
of $V$ given by $E'\otimes M$ and project to the quotient.
Its second component there is exactly $S_{z'}\otimes I$.
The identity
\[
           \langle z' x,w y\rangle=\langle z' y,w x\rangle
\]
for coordinatewise products provides the symmetry of
Lemma~\ref{br:tensoriso}. Let $Z_1$ be the kernel of
$z'\mapsto T_{z'}|_{M_0}$, of codimension at most $2j$
in $Z$. In the quotient the products $X_0 Z_1$ lie in the
graph of $P$ over $D^\vee\otimes M_0$, by that lemma.
This gives
\begin{equation}\label{br:smalltarget}
      \dim X_0 Z_1\le N/2-dj+2d\le N/2 .
\end{equation}
In particular $z_1=\dim Z_1\ge\delta+1+k-2j\ge(\delta-1)/2$
since $b\ge80$, $j\le4b$.
If $N-z<\delta-1$, \eqref{br:reverse} gives
\[
        \dim X_0 Z_1\ge (N+z)/2-2j>N/2,
\]
impossible. Otherwise \eqref{br:reverse} and
\eqref{br:smalltarget} give
\[
    \delta+1+k-2j+(\delta-1)/2
              \le N/2-dj+2d\le s+2j-1+2d .
\]
Thus $s\ge3\delta/2-4j-2d>3b^2/4-21b$,
the required contradiction.

\smallskip
\noindent\textit{Anti-invariant double cover.}
On the quotient $B'$ of genus $p$, write
$H_-=H^0(L)$ with $L=K_{B'}\otimes\eta$ of degree $n-1$,
where $\eta^2$ is the branch line bundle.
Let $R'$ be the fixed divisor of $U$ downstairs,
$v'=\deg R'$, $h'=h^0(\mathcal O_{B'}(R'))$.
The fixed divisor upstairs is its pullback, of degree $2v'$,
including at branch points since the anti-invariant canonical
summand evaluates there by a local generator $dx/z$ for
$x=z^2$. We have
\[
        N=n-1-v',\quad \dim W=n-p-h',\qquad
                        N-\dim W=p-1-v'+h'.
\]

Here $z\ge\delta$ directly from the definition of $Z$.
The products $X_0 Z$ restrict to functionals on $W$
belonging to a space of dimension at most $2d$, by
\eqref{br:allowed} and $\pi(X_0)=D\otimes M_0$.
It follows that
\[
                  \dim X_0 Z\le p-1-v'+h'+2d.
\]
Here $p-1-v'+h'\le p$ and also $p-1-v'+h'\le N/2+1$.
For the latter, if $R'$ is nonspecial the expression
vanishes, and otherwise use $h'\le1+v'/2$ and
$n\ge2p-1$. Thus in all cases we may use the upper bounds
$p+2d$ and $N/2+1+2d$ for the product dimension.
If $N-z<\delta-1$, \eqref{br:reverse} with $Z_1=Z$
gives $\dim X_0Z\ge(N+z)/2>N/2+1+2d$, a contradiction.
Otherwise
\[
       \delta+(\delta-1)/2\le p+2d\le s+2d ,
\]
since $U$ is anti-invariant. This contradicts the same
assumption on $s$ and finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{br:threepower}]
Let $H_*(g)$ denote the minimum of all possible complementary
dimensions over all multiplicities for very general $A$
of dimension $g$. As before this is well-defined by
countability. Put $b=g-1\ge80$. We claim
\begin{equation}\label{br:rec3}
       H_*(b+1)\ge\min\big\{3b^2/4-21b,\
                                     \lceil b/2\rceil H_*(b)\big\}.
\end{equation}

Take the rank-one degeneration of Lemma~\ref{one}, with
abelian part $B$ and jointly general extension parameter
$z\in B$. Keep a single specified injection from the original
$A$ into $J(C)$, for example the first of the given copies.
Let $C_v$ be the normalization components carrying $B$,
with
\[
          J(C_v)\sim B^{j_v}\times D_v,\qquad
          j_v>0,\quad s_v=\dim D_v
\]
and $j_v$ maximal. We have $\sum_v s_v\le\dim D_0$ even if
the complement acquires additional copies of $B$.

The dual of the specified injection on abelian parts gives
a projection of the product of the normalization Jacobians
to $B$, written as a sum of homomorphisms $\psi_v$.
By the class map for toric extensions there is a single
simple circuit and hence a simultaneous equation
\[
              \sum_v\psi_v([P_v-Q_v])=a z,\qquad
                            0\ne a\in\Z ,
\]
after clearing denominators and torsion. Indeed the
injection has a quasi-retraction so induces an injection
on toric parts up to isogeny. The resulting character map
is nonzero on some simple circuit. Its class projected by
the dual of the original injection is the corresponding
nonzero multiple of the original extension class by
functoriality. This reasoning allows arbitrary extra copies
in the complement. The circuit contributes at most one
pair per normalization component. Equal points represent
the zero contributions.

Retain this equation and all isogenies in a dominant
incidence as in Lemma~\ref{one}. If some $C_v$ varies at
fixed general $B$, Proposition~\ref{br:cost} gives
$s_v\ge3b^2/4-21b$. If no carrier varies, there must be at
least $\lceil b/2\rceil$ carriers. Indeed at fixed curves
there are only countably many homomorphisms, and each pair
of points supplies at most two parameters to the displayed
equation whose right side fills $B$. Each carrier costs at
least $H_*(b)$. This proves \eqref{br:rec3}.

Theorem~\ref{br:nosmall} gives $H_*(b)\ge b$. First using
this in \eqref{br:rec3} yields
$H_*(b+1)\ge\min(3b^2/4-21b,b^2/2)\ge2(b+1)$ for $b\ge80$.
Thus the second term of \eqref{br:rec3} is at least $b^2$
for $b\ge81$. For $b=80$, already $b^2/2\ge3b^2/4-21b$.
This proves the theorem.
\end{proof}

\begin{cor}\label{br:sharppower}
For $g\ge82$ the bound in Theorem~\ref{br:threepower}
may be replaced by
\[
              \dim D_0\ge
                   \left\lceil 3(g-1)^2/4-5(g-1)\right\rceil.
\]
\end{cor}
\begin{proof}
Use again the one-node degeneration with $b=g-1$.
Each carrier costs at least $3(b-1)^2/4-21(b-1)$ by
Theorem~\ref{br:threepower}. For $b\ge81$ twice this amount
exceeds $3b^2/4-5b$. Thus, if the new bound fails, there is
just one carrier, and the common point-difference equation
in the proof of that theorem gives $k\ge b-2$.
Repeat the proof of Proposition~\ref{br:cost} with
$s<3b^2/4-5b$. All preliminary exclusions remain valid,
including $j=1$, since $\gamma(b)-b>3b^2/4-5b$.
The anti-invariant case already gives
$s\ge3\delta/2-1/2-2d>3b^2/4-5b$.

In the birational case we sharpen the estimate for the
codimension of $Z_1$. Let $t$ be the dimension of the image
of $z'\mapsto T_{z'}$ in Lemma~\ref{br:tensoriso}. Then
\begin{equation}\label{br:rankT}
       N\ge\delta t-\binom{t-t_0}2\ge\delta t/2,
       \qquad t_0=\dim T(\ker S).
\end{equation}
Indeed for $x,y$ in the chosen lift of $V$ the functional
$\langle z'w,xy\rangle=\langle z'x,wy\rangle$
has matrix
\[
                   S_{z'}\otimes T_w+S_w\otimes T_{z'} .
\]
The two terms involving $P$ cancel by skew symmetry.
These matrices span a space of dimension at most $N$
since they depend linearly on the coordinatewise product
$z'w$. Their span contains
$\Sym^2 D^\vee\otimes T(\ker S)$. Modulo this latter
space, $T$ factors through $S$ by a map of rank $t-t_0$.
In bases adapted to its kernel the span of symmetrized
tensors then has dimension
$\delta(t-t_0)-\binom{t-t_0}2$, by counting a full rectangle
and a symmetric square block. This proves \eqref{br:rankT}.

Since $j\le4b$ and $s<3b^2/4$, we have $N<19b^2/2$,
so \eqref{br:rankT} gives $t\le40$. As $\dim\ker S\ge k+1$,
choose nonzero $w$ in $\ker S\cap\ker T$. Multiplication
by $w$ sends the lift of $V$ into $J_0$. It is injective
there since $\ker S=(XW)^\perp$ is in uniform position
and $w$ has at least $\dim XW+1\ge\dim X$ coordinates
in its support, while $X$ is itself in uniform position.
The same monodromy argument as before applies to both
spaces. We obtain
\[
                  dj\le\dim J_0\le N/2-dj\le s+2j-1 .
\]
Thus $(b-4)j\le s-1$, and $j\le3b/4+4$ for $b\ge81$.
Consequently $N\le3b^2+8b$ and \eqref{br:rankT} forces
$t\le6$. Indeed for $7\le t\le40$ its lower bound would
be at least $7\delta-21>3b^2+8b$.

Now $\dim Z_1\ge z-6$. The same product estimate
\eqref{br:reverse} and upper bound \eqref{br:smalltarget}
give
\[
               s\ge k+3\delta/2+3/2-6-2j-2d .
\]
With $k\ge b-2$, $d=b-2$ and $j\le3b/4+4$, the right
hand side is at least $3b^2/4-19b/4-9>3b^2/4-5b$,
as desired.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:main}]
Combine Theorem~\ref{br:nosmall} and
Corollary~\ref{br:sharppower}.
\end{proof}

\section{Independent factors with arbitrary multiplicities}
\label{br:jointsec}

The coefficient of the sum of the squares persists if
arbitrarily many independently varying factors occur with
different multiplicities. We require joint very generality
in the ordered product of moduli spaces.

\begin{thm}\label{br:joint}
Fix $m\ge100$ and a finite nonempty list $g_i\ge m$.
For a very general tuple $(A_i)\in\prod_i\Acal_{g_i}$,
let
\[
                 J(C)\sim\prod_i A_i^{l_i}\times F,
                 \qquad l_i\ge1 .
\]
Put $c_m=3/4-16/m$ and define
\[
          \Lambda_m(t)=\min\{c_m(t-1)^2,\ m(2^{t-m}-1)\}.
\]
Then, simultaneously for all positive multiplicities,
\[
           \dim F\ge\sum_i\Lambda_m(g_i).
\]
In particular for $\mu=\min_i g_i\ge110$ one has
\[
               \dim F\ge\left(\frac34-\frac{20}{\mu}\right)
                                      \sum_i g_i^2 .
\]
The error is uniform in the number of factors and their
multiplicities.
\end{thm}

For the last bound take
$m=\mu-\lceil\log_2(2\mu)\rceil\ge100$, with $m\ge9\mu/10$.
At $t=\mu$ the exponential term is at least
$m(2\mu-1)>c_m(\mu-1)^2$, and it more than doubles
at every next step. The quadratic term thus applies to all
$g_i$. Use $(g_i-1)^2\ge(1-2/\mu)g_i^2$. No assertion of joint very
generality follows from the individual projections alone.

\begin{lem}\label{br:nosimple}
For independent
very general targets of dimensions $b_i\ge m$ put
\[
             G=\sum_i b_i,\qquad Q=\sum_i b_i^2 .
\]
Every curve whose Jacobian surjects onto their product
has genus at least $3Q/4-7G/4+5/2$.
\end{lem}
\begin{proof}
The dimension of the
product locus is $(Q+G)/2$, by uniqueness of the
decomposition into indecomposable principally polarized
factors up to finite permutations. Use $u=G-1$ and
$d=(Q-G)/2$ in Theorem~\ref{family}.
\end{proof}

\begin{lem}\label{br:blocks}
In Lemma~\ref{br:tensoriso} allow
$V=\bigoplus_i D_i\otimes M_i$, $\dim D_i\ge3$, and
replace the matrix of the second component by
\[
                    B_z=\bigoplus_i S_{i,z}\otimes I ,
\]
where $S$ surjects onto $\bigoplus_i\Sym^2 D_i^\vee$.
Then
\[
               A_z=\bigoplus_i (I\otimes T_{i,z})+P B_z
\]
with $T_{i,z}$ symmetric and $P$ skew as before.
\end{lem}
\begin{proof}
The diagonal blocks follow directly from
Lemma~\ref{br:tensoriso}, using the whole parameter space.
For $i\ne j$ write $A_{ij}(z):V_j\to V_i$ for the
off-diagonal block and abbreviate the corresponding
symmetric blocks of $B$ to $B_i,B_j$.
Use orthonormal coordinates for the auxiliary identity
matrices. The identity to use is
\[
 A_{ji}(z)^{\mathsf t} B_j(w)-B_i(w)A_{ij}(z)
       = A_{ji}(w)^{\mathsf t} B_j(z)-B_i(z)A_{ij}(w).
\]
Take $B_j(z)=0$ and choose $w$ with only $B_i(w)=I$
nonzero. Then $A_{ij}(z)=B_i(z)A_{ij}(w)$.
Substituting this formula for two arbitrary parameter
values with zero $j$th block shows that every commutator
of symmetric matrices on $D_i$ kills the image of
$A_{ij}(w)$. These commutators have no common kernel,
as seen from diagonal and elementary symmetric matrices.
Thus $A_{ij}(w)=0$, and the displayed identity with this
same $w$ and arbitrary $z$ gives
$A_{ij}(z)=-A_{ji}(w)^{\mathsf t}B_j(z)$.
The constants in the two opposite blocks are negative
transposes, as is seen by evaluating at the single-block
identities. This proves the result.
\end{proof}

\begin{prop}\label{br:jointcost}
Use the notation $G,Q$ of Lemma~\ref{br:nosimple} and put
$c_m=3/4-16/m$. Suppose
\[
            J(C)\sim\prod_i B_i^{j_i}\times F_1,
            \qquad j_i\ge1,\qquad s=\dim F_1
\]
in a family dominating the ordered product of the
$\Acal_{b_i}$. If the variation in curve moduli with
all $B_i$ fixed is positive, then $s\ge c_m Q$.
\end{prop}
\begin{proof}
Suppose otherwise. Write
\[
           a_0=\sum_i b_i j_i,\quad J_*=\sum_i j_i,\quad
           n=a_0+s,\quad U=\bigoplus_i E_i\otimes M_i ,
\]
where $E_i=H^0(B_i,\Omega^1)$ and $M_i=\C^{j_i}$.
Each distinct pair of very general targets has no
nonzero homomorphism, even for equal dimensions.
Thus the induced polarization is block diagonal with
nondegenerate symmetric multiplicity forms. As before
we may use orthonormal coordinates in each $M_i$.
By Lemma~\ref{lem:xiao} for the fixed product quotient
\[
                  a_0\le5s+1,\qquad J_*\le4Q/m .
\]
We give the changes to the proof of Proposition~\ref{br:cost}
in detail.

By Lemma~\ref{br:nosimple} the minimum for the product
with one copy of each target is at least
$\gamma_0=3Q/4-7G/4+5/2$. Thus the map to the full product
with multiplicities is birational onto its image. Otherwise
the normalization has genus at least $\max(a_0,\gamma_0)$,
giving $s\ge\gamma_0-1>c_mQ$ as $G\le Q/m$.
Likewise if the moving system has degree two and nonzero
trace, that trace is injective, again giving $s\ge\gamma_0-1$.
For degree at least three the genus $p$ of the normalized
moving image satisfies $p\ge(Q-3G)/2+1$.
Indeed take the subsystem of one copy of each target.
Its moving-divisor budget is $(Q-G)/2$, and the complete
pullback of the hyperplane system on its own normalized
image gives precisely the argument of
Proposition~\ref{br:cost} with $b$ replaced by $G$
and $\binom b2$ by $(Q-G)/2$.
Consequently $s\ge2p-2\ge Q-3G>c_mQ$ as before.

In the remaining cases let $r_i=\min(2,j_i)$ and choose
general nondegenerate $r_i$-planes $M_i^0\subset M_i$.
The subsystem $\bigoplus E_i\otimes M_i^0$ preserves
the fixed divisor and is birational on the normalized
moving image. To verify this, the condition that a
nonzero projective tensor tuple vanish on the chosen
subspaces is empty if any nonzero block is retained
in full. Otherwise it has codimension
$2\sum_i\operatorname{rank}(x_i)$ if nonempty.
This avoids base points on the curve. For secants use
ordered pairs of distinct image points and a point of
their joining line. This incidence has dimension three.
The locus where the sum of the block ranks is one
has dimension at most two. Otherwise the irreducible
incidence is contained in one of the individual Segre
loci, contradicting nondegeneracy in the presence of
multiple blocks, and contradicting the ruling argument
of Theorem~\ref{br:nosmall} for a single block of
multiplicity at least two. A single block of multiplicity
one is retained in full. It follows that the generic
projection has at most finitely many coincidences.

Choose $\alpha$ general in the subsystem and denote by
$D_i$ the quotient of $E_i$ by the span of its $r_i$
components there. Identify $D_i$ with a general complement.
Write
\[
       d_i=b_i-r_i,\qquad \delta=\sum_i\binom{d_i+1}2
                              \ge (Q-3G)/2 .
\]
Choose in each $M_i^0$ a nonisotropic line $L_i^0$.
Use the notation $X,W,Z,N$ of Proposition~\ref{br:cost}
on the moving zeros, downstairs in the anti-invariant case.
The spaces $V$ and $X_0$ are now
\[
          V=\bigoplus_i D_i\otimes M_i,\qquad
          X_0=\ee\left(\bigoplus_i D_i\otimes L_i^0\right).
\]
By joint dominance we have all the independent horizontal
pairings in Lemma~\ref{br:blocks}. In particular
$\dim X_0^2\ge\delta$, since each line is nonisotropic,
and $z=\dim Z\ge\delta$ by the definition of $Z$.
The same monodromy argument applies with the new
subsystem, so \eqref{br:reverse} is available.

For the birational moving system let
$Z_1\subset Z$ be cut out by all the equations
$T_{i,z'}|_{L_i^0}=0$ from Lemma~\ref{br:blocks}.
Their combined codimension is at most $J_*$. In particular
$z_1\ge\delta-J_*\ge(\delta-1)/2$. The radical computation
of Proposition~\ref{br:cost} gives
\[
        \dim X_0 Z_1\le N/2-\sum_i d_i j_i+\sum_i d_i
                           \le\min(N/2,\ s+2J_*+G).
\]
If $N-z<\delta-1$, the lower bound in \eqref{br:reverse}
is at least $(N+z)/2-J_*>N/2$, impossible.
Otherwise
\[
             s\ge 3\delta/2-3J_*-G-1/2
                 \ge 3Q/4-12Q/m-13G/4-1/2>c_m Q .
\]
For the anti-invariant double cover, the bound via restriction
of products to $W$ in Proposition~\ref{br:cost} gives
\[
           \dim X_0 Z\le\min(N/2+1+G,\ p+G),\qquad p\le s .
\]
The same application of \eqref{br:reverse} to $Z_1=Z$
first rules out $N-z<\delta-1$ by $\delta/2>G+1$,
then gives $s\ge3\delta/2-G-1/2>c_mQ$.
The contradictions prove the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{br:joint}]
Use the function $\Lambda_m$ in the statement.
Use induction on the nonnegative integer
$\sum_i(g_i-m)$, with no restriction on the number of
terms. The case of sum zero is immediate. Choose an index
$i$ with $g_i>m$ and degenerate that factor in one toric
direction, with $b=g_i-1\ge m$. The remaining factors are
kept very general independently of this degeneration.
Write $B_i$ for its limiting abelian part, with extension
parameter $z$, and $B_j$ for the other targets.
Thus $b_i=b$ and $b_j=g_j$ for $j\ne i$.
As in Lemma~\ref{one}, these data may be taken jointly
at the generic point of the product of the rank-one
boundary with the remaining moduli spaces.

On each normalization component carrying some $B_j$ write
\[
     J(C_v)\sim\prod_{j\in I_v}B_j^{a_{vj}}\times F_v,
     \qquad s_v=\dim F_v,
\]
using the full multiplicities and the nonempty set $I_v$
of indices present. Every index occurs in at least one set.
Let $e$ be the number of additional copies of $B_i$ in
the abelian part of the original $F$. Then
$\dim F\ge eb+\sum_v s_v$. Induction applies separately
to each tuple indexed by $I_v$, since its induction
parameter has dropped and each such projection of the
ordered tuple is very general. It gives
\[
                        s_v\ge\sum_{j\in I_v}\Lambda_m(b_j).
\]

If some component carrying $B_i$ varies over fixed
$B_j$ for all $j$, it also varies when only those with
$j\in I_v$ are fixed. By Proposition~\ref{br:jointcost},
$s_v\ge c_m\sum_{j\in I_v} b_j^2$. This gives
$\Lambda_m(g_i)$ in place of $\Lambda_m(b)$, since
$c_m b^2\ge\Lambda_m(b+1)$, as well as all the other required
terms on that component. Summing proves the assertion.

If no such component varies, then $e\ge1$ and at least
two components carry $B_i$. Indeed if there is only
one such component, the dual of any specified original
injection of the degenerating factor is supported there.
If $e=0$, the old multiplicity space maps onto the entire
new multiplicity space over $\Q$, since $\End^0 B_i=\Q$.
We can in this case choose a rational linear combination
of the old injections with nonzero dual supported on one
selected carrier. Either case produces a single
point-difference equation
$\psi_v([P-Q])=a z$ with $a\ne0$ by the circuit argument.
This forces at least $b-2>0$ dimensions of variation of
that component at fixed full tuple, by the same countable
incidences as before. It contradicts the present case.

Finally $eb+\sum_v s_v$ then contributes at least
$b+2\Lambda_m(b)$ for the selected index. This is at least
$\Lambda_m(b+1)$, by the two inequalities
\[
       b+2c_m(b-1)^2\ge c_m b^2,\qquad
       b+2m(2^{b-m}-1)\ge m(2^{b+1-m}-1).
\]
The other indices are covered by the original
inductive estimates. This completes the proof.
\end{proof}

\section{Auxiliary factors from a prescribed countable collection}
\label{br:countable}

Fix any countable collection $\mathcal F$ of complex abelian
varieties. Without loss of generality close it under isogenies,
products and taking abelian subvarieties up to isogeny, and
include the trivial variety. These operations retain countably
many isomorphism classes, by complete reducibility and
countability of finite subgroups. Consider
\begin{equation}\label{br:freedec}
             J(C)\sim \prod_i A_i^{l_i}\times F_0\times F,
                    \qquad F_0\in\mathcal F,\quad l_i\ge1 .
\end{equation}
The dimension of $F_0$ will not be included in the cost.
For example, $\mathcal F$ can contain all abelian varieties
defined over $\overline{\Q}$. The order of these quantifiers
matters because the collection is fixed before taking the
very general tuple, and may not depend on it.

\begin{thm}\label{br:freeall}
For a very general tuple in $\prod_i\Acal_{g_i}$, $g_i\ge4$,
every decomposition \eqref{br:freedec} satisfies
\[
      \dim F\ge
       \max\left\{
              \sum_i\frac{(g_i-1)(g_i-2)}{12},\
              \sum_i\frac{(g_i-1)(3g_i-10)}{24}
           \right\}.
\]
In particular no product of positive powers of the indicated
factors, even after multiplication by any member of
$\mathcal F$, is isogenous to a smooth Jacobian.
\end{thm}

\begin{proof}
We allow dimensions three as well, assigning zero cost
to those factors. For a list of dimensions $b_i\ge3$
put $G=\sum_i b_i$, $d=\sum_i\binom{b_i}2\ge G$.
We first check a variation estimate for a family as in
\eqref{br:freedec}, dominant over this ordered list of
targets. Keep $F_0$ fixed in the family and suppose that
there is positive variation of the curve at fixed tuple.
Write $s=\dim F$, $n=g(C)$. The fixed quotient in Lemma~\ref{lem:xiao}
includes $F_0$ and all the powers of the $B_i$
of dimensions $b_i$. Thus $n\le6s+1$, and $s>0$.
We claim
\begin{equation}\label{br:smallbudget}
                n\ge 1+\max(d,3d/2-G).
\end{equation}

Apply the moving-divisor argument to the space $U$ for
just one copy of each $B_i$, of dimension $G$. The
complement $T$ is nonzero since $s>0$. The variation on
this product has dimension $d+G$. If the moving system is
birational, the product lemma with the nonzero evaluation
of $T$ gives $x\ge d$ in the notation of Lemma~\ref{budget}.
Indeed $Y=\ee_D T$ is nonzero for general moving zeros,
by avoiding the zeros of one nonzero differential in $T$.
Thus $Y$ has full support, and
$G-2+\dim Y\le2x-1-d$ with $\dim Y\ge x-G+1$.
If $d>2G$, the two-step argument of
Theorem~\ref{family} gives the stronger
$x\ge(3d+1-2(G-1))/2$. Degree at least three gives
$n\ge1+3d/2$.

For degree two, let the quotient have genus $p$.
The complete pullback argument of Proposition~\ref{br:cost}
with the system $U$ gives $p\ge d-G+1$. Thus
$n\ge2d-2G+1$, sufficient when $d\ge2G$.
Otherwise the trace on $U$ is either zero or injective.
If zero we have $n\ge G+p\ge d+1$.
If injective, then $p\ge G$ and $n\ge2G-1$.
This suffices unless $d=2G-1$ and $p=G$, $n=2G-1$.
Then the cover is \'etale and the quotient Jacobian is
isogenous to the product of one copy of each fixed target.
By countability, Torelli and finiteness of \'etale double
covers on a fixed curve this gives zero variation at fixed
tuple, impossible. This proves \eqref{br:smallbudget}.

We have proved, for such a varying family,
\[
          s\ge\max\left\{\sum_i\frac{b_i(b_i-1)}{12},\
                            \sum_i\frac{b_i(3b_i-7)}{24}\right\}.
\]
Use now the induction of Theorem~\ref{br:joint}, with
$m=3$ and the two functions
\[
        L_1(t)=\frac{(t-1)(t-2)}{12},\qquad
        L_2(t)=\frac{(t-1)(3t-10)}{24}
                    \quad(t\ge4),\qquad L_1(3)=L_2(3)=0.
\]
For each function separately, the varying-component
estimate gives the bound at the previous dimension, since
it uses $L_\nu(b_i+1)$ for every represented index and
the functions are increasing. In the split case one has
$b+2L_\nu(b)\ge L_\nu(b+1)$ for every $b\ge3$, as follows
immediately by substitution. This applies the induction
for each sum separately.

For clarity, $F_0$ has good reduction throughout this
geometric degeneration since it is constant. At the
terminal level no very general factor, including the
degenerating factor in dimension $b$, is isogenous to a
factor of $F_0$, by countability and joint generality.
On each normalization component split off the full
isotypic parts belonging to $\mathcal F$ as its own
auxiliary factor. The remaining complementary dimensions,
together with $eb$ for $e$ additional copies of the selected
factor, sum to at most $\dim F$. The marked-point argument
and the induced homomorphisms to the varying factors are
unchanged. One may include all the countably many fixed
varieties in a countable field of definition before taking
generic points. This justifies the use of the induction
with the prescribed collection.
\end{proof}

\begin{thm}\label{br:freehalf}
With the same quantifiers as in Theorem~\ref{br:freeall},
for $\mu=\min_i g_i\ge110$ one has
\[
                    \dim F\ge
                       \left(\frac12-\frac{10}{\mu}\right)
                                           \sum_i g_i^2 .
\]
\end{thm}
\begin{proof}
We show that the varying-component bound of
Proposition~\ref{br:jointcost}, in the presence of any
$F_0\in\mathcal F$, remains valid with
$c'_m=1/2-8/m$ for $m\ge100$. This implies the result by
the same induction with
$\Lambda'_m(t)=\min(c'_m(t-1)^2,m(2^{t-m}-1))$
and $m=\mu-\lceil\log_2(2\mu)\rceil$.
As just explained, the uncharged factors remain in
$\mathcal F$ throughout.

In the notation of Proposition~\ref{br:jointcost}, put
$f_0=\dim F_0$. If $f_0=0$, the proposition already suffices.
Otherwise include the full space $U_f$ from $F_0$ in $U$,
so $a_0=\dim U=f_0+\sum_i b_i j_i$ and $n=a_0+s$.
Under the contrary assumption $s<c'_m Q$, Lemma~\ref{lem:xiao} gives
$a_0\le5s+1$ and $J_*=\sum_i j_i\le3Q/m$.
The preliminary exclusions still apply. The normalization
of a nonbirational curve map still has genus at least
$\max(a_0,\gamma_0)$ and the moving system for one copy
of each variable target factors through the full moving
image. The trace dichotomy uses all of $U$.

Include $U_f$ in full in the projecting subsystem used to
choose $\alpha$. The codimension argument for secants still
applies, since any vector with nonzero component there is
automatically retained. The map $\pi:W\to V$ kills the
evaluation $X_f$ of $U_f$ because the period of $F_0$
is constant and the summands are mutually orthogonal.
Here there are no homomorphisms between the variable and
constant factors at a very general tuple. As $\alpha$
has nonzero variable component, $\dim X_f=f_0$.
The horizontal functionals on $XW$ still have dimension
$\delta=\sum_i\binom{d_i+1}2\ge(Q-3G)/2$. Indeed they
kill the evaluation kernel as before, with zero pairing
on the fixed block. Their inverse image $Z$ in the
coordinate space thus has dimension at least $\delta$.
Both $X_f$ and $Z$ are in uniform position, so
\[
                      \dim X_f Z\ge\min(N,f_0+\delta-1).
\]

In the birational case use the residue pairing and
$J_0=W^\perp\cap\ker\pi$ as before. We claim
$X_f Z\subset J_0$. For $x\in X_f$ and $z'\in Z$ one
has $z'x\in W^\perp$ by the vanishing on the fixed block.
Put $u_{z'}=\pi(z'x)$. For $w\in Z$, applying the
pairing to the product of $z'x$ with an arbitrary lift
in $X$ of $V$ gives
\[
                        B_w u_{z'}= B_{z'} u_w ,
\]
where $B_{z'}=\bigoplus S_{i,z'}\otimes I$ is the matrix
of the horizontal pairing. Indeed this is the equality of
the two ways to pair the coordinatewise product of $w,z'$,
$x$ and the lift. Taking $w$ with $B_w=I$ shows that every
$u_{z'}$ is $B_{z'}u_w$. Substitution for arbitrary
parameters forces all blockwise commutators to kill $u_w$.
Their common kernel is zero, proving the claim. It follows
that
\[
            f_0+\delta-1\le\dim J_0
                 \le N/2-\sum_i d_i j_i
                 \le s+f_0+2J_*-1 .
\]
Here saturation at $N$ is impossible by the middle bound.

In the anti-invariant case the fixed block instead gives
$X_f Z\subset W^\perp$ on the quotient. Since $W$ has
positive dimension and $\dim W^\perp\le p\le s$ in the
notation of Proposition~\ref{br:cost}, we obtain
$f_0+\delta-1\le s$. Thus in either case
\[
             s\ge\delta-2J_*
               \ge Q/2-3G/2-6Q/m>c'_m Q ,
\]
as required. In particular the auxiliary dimension $f_0$
has been eliminated without imposing any bound on it.
\end{proof}

\appendix
\section{Lifting small quadratic sections}\label{app:sections}

\begin{thm}\label{br:focal}
One has $\gamma(6)\ge24$ and, for $g\ge7$,
\[
                  \gamma(g)\ge\left\lceil
                         \frac{3g^2-3g+10}{4}\right\rceil .
\]
\end{thm}

We work first with a birational moving system and the spaces of
Theorem~\ref{br:residue}. Write $d=\binom g2$, $u=g-1$, and
\[
        k=\dim Z',\quad f=\dim (Z')^2=2k-1+\delta .
\]
We have $k\ge d$ and
\begin{equation}\label{br:small}
       X^2\perp(Z')^2,\qquad 0\le\delta\le N-d-2k+1.
\end{equation}
Indeed the orthogonality follows from the isotropy of $XZ'$.
The hyperplane $Z'$ is intrinsic. In the notation of
Lemma~\ref{br:tensoriso} with $\dim M=1$, changing the isotropic complement changes
$A_z$ by a fixed skew map times $M_z$. The scalar $\ell$ is
unique since a scalar matrix of rank at most one is zero,
as seen by evaluating a difference of two such descriptions
at rank-one $M_z$. In a rational trivialization over the
generic hyperplane all constructions are therefore defined
over its function field, and $\ell(1)=1$.

The columns of a basis of $Z'$ give $N$ points
$\Sigma\subset\PP^{k-1}$ in symmetric position. Indeed the
full symmetric group on the moving zeros acts on these
columns by the same permutation over the generic hyperplane. To make
this equivariance literal, first trivialize the canonical
line by a fixed rational differential nonvanishing at the
moving points. All multipliers and diagonal residue weights
are then compatible with the permutation of the points.
The rank on every subset of a given size is constant. This
implies uniform position, in particular the columns are
nonzero and projectively distinct, and the action on the
points is still the full symmetric group. The same argument
applies to every power. Lemma~\ref{eval} now gives
$\delta\ge0$.

\begin{prop}\label{br:lift}
Suppose $0\le\delta<(k-1)/2$, $N>2(k-1+\delta)$
and $N<4d$. If $\Sigma$ is contained in a curve of degree
at most $k-1+\delta$, there is an integral curve $R_H$ in
the original general hyperplane $H\subset\PP^u$ containing
the $N$ points of the original hyperplane section. Its
degree $s$ and geometric genus $q$ satisfy
\[
             d\le2s+1-q,\qquad 2s\le N-2k,\qquad q\le\delta.
\]
\end{prop}
\begin{proof}
Take the reduced support of the asserted curve, with no
isolated points. An irreducible component in a proper linear
subspace contains at most its degree plus one points of
$\Sigma$, by linear general position. Thus there is a
nondegenerate component $B_0$ of degree $m=k-1+e$ with
$0\le e\le\delta$. The remaining components contain at most
$2(\delta-e)$ points. Since $N-2(\delta-e)>2m$,
every quadric through $\Sigma$ contains $B_0$.

In fact this nondegenerate component is unique in the base
of these quadrics. If two distinct nondegenerate integral
curves were in the base, cut their union by a general
hyperplane and take two disjoint projective bases of its
vector space of dimension $a=k-1$, one from each section.
The squares of these two bases span dimension at least
$3a/2$. To see this, use the first basis as the standard
basis and let $B$ be the matrix of the second. In an equality
$\operatorname{diag}(c)=B\operatorname{diag}(b)B^{\mathsf t}$
one has $c_i(B^{-1})_{ji}=B_{ij}b_j$. Each coordinate $c_i$
not identically zero in the solution space is therefore
proportional to an active $b_j$. In turn this $b_j$ is
proportional to at least two distinct active $c_i$, since
column $j$ of $B$ is not a coordinate vector. The dimension
of the common span of squares is at most $a/2$.
The Hilbert function of the union at two is consequently at
least $k+3(k-1)/2>2k-1+\delta$, a contradiction.
Uniqueness and Galois transitivity now imply that $B_0$ contains all the
points. Its arithmetic genus is at most $e$ by Castelnuovo's
bound. All marked points are smooth, since otherwise by
transitivity they would all be singular.

On the normalization $B$ of genus $p\le e$ let $L$ denote
the pullback of $\mathcal O(1)$, and let
$V\subset H^0(B,L)$ be the $k$-dimensional system inducing
$B_0$. We use the following elementary observation to avoid
any projective normality assumption. There is an effective
divisor $F$ of degree at most $2(e-p)$, disjoint from the
marked divisor $\Delta$, such that
\begin{equation}\label{br:lowrank}
                  H^0(B,2L-F)\subset V^2 .
\end{equation}

Indeed each functional $\chi$ on $H^0(2L)$ annihilating
$V^2$ induces on $H^0(L)$ a symmetric pairing of rank
$r\le2(e-p)$, since $V$ is isotropic of codimension $e-p$.
By Serre duality the corresponding extension
\[
           0\longrightarrow K_B-L\longrightarrow E
                       \longrightarrow L\longrightarrow0
\]
has connecting map equal to that pairing. Thus
$h^0(E)=k+e-p-r\ge k-e+p>2p$.
There is a saturated line subbundle $P\subset E$ with
at least two sections. Otherwise the kernel of
$\bigwedge^2 H^0(E)\to H^0(K_B)$ misses the Grassmannian
of two-planes projectively, giving
$p\ge2h^0(E)-3$, impossible here. It follows that
$\deg P>2p-2$. Otherwise both $P$ and $K_B-P$ would have
at most $p$ sections. Thus all sections come from $P$.
The map $P\to L$ is nonzero and identifies $P=L-F_\chi$
for an effective divisor of degree $r$ by Riemann--Roch.
Pulling the extension back to $P$ splits it, so $\chi$
vanishes on $H^0(2L-F_\chi)$.

For completeness the supports can be chosen simultaneously.
A functional of rank $r$ cannot be supported on a divisor
of smaller degree, since the pairing then factors through
restriction to that divisor. The restriction of $H^0(2L)$
to a union of three of the above divisors is surjective,
as $2m-6(e-p)>2p-2$. Choose $\chi_0$ of maximal rank.
For any $\chi$, a general combination $\chi_0+c\chi$
has minimal support the union, with maximum multiplicities,
of $F_{\chi_0}$ and $F_\chi$. This follows by comparing the
highest nonzero local jet at each point in the union and
using surjectivity also after adjoining $F_{\chi_0+c\chi}$.
Maximality forces $F_\chi\le F_{\chi_0}$. Hence the common
minimal divisor $F$ exists and is invariant under the
Galois action. Its degree is less than $N$, so it misses
$\Delta$. This proves \eqref{br:lowrank}.

By \eqref{br:small} and \eqref{br:lowrank} the space $X^2$,
up to coordinate scalings, is an evaluation subspace of
\[
                     H^0(B,K_B+\Delta-2L+F).
\]
This is ordinary evaluation duality. The total residue
pairing gives the inclusion of this last evaluation space
in the dual of the evaluation of $H^0(2L-F)$, and dimensions
agree by Riemann--Roch, since $2p-2<2m-\deg F<N$.
The displayed bundle has degree at most
$2p-2+N-2m+2(e-p)=N-2k$.

Arrange lifts of the products of a basis of $X$ in a symmetric
matrix of sections of this bundle. Its two-row minors vanish
at the $N$ marked points. They vanish identically since
$2(N-2k)<N$. After removing the common zero divisor, this
matrix maps $B$ to the quadratic Veronese variety. Inverting
the Veronese map gives a morphism to the original hyperplane
$H$, taking the marked points to the original hyperplane
section. Its integral image $R_H$ has degree $s$ with
$2s\le N-2k$ and geometric genus $q\le p$. Its quadrics
have rank at least $d$ on the marked points. On the
normalization the pullback of $\mathcal O(2)$ is nonspecial,
since otherwise Clifford gives $d\le s+1$, impossible in
the numerical ranges below. More generally the assumption $N<4d$ and $2s\le N-2k$
give $s<d$ since $k\ge d$. If $s=d-1$, the inequality
$d\le2s+1-q$ follows from $q\le\delta<(k-1)/2$
and $k\le(N-d+1)/2<(3d+1)/2$.
This proves the proposition.
\end{proof}

\begin{lem}[Lifting the original section]\label{br:focus}
With $R_H$ as above, assume
\[
       N>4s+2q-2,\qquad s+2-2q>g,\qquad
       d+1>g+s+q,\qquad d>s+1 .
\]
Then such a family of hyperplane sections is impossible.
\end{lem}
\begin{proof}
Over a generically finite cover of the open set of hyperplanes
we can spread out the normalized curves mapping onto $R_H$
and the $N$ marked points. Take the cover generically
\'etale and the family smooth after shrinking. On a general
normalized fibre $F$ with map $f:F\to\PP^u$, wedge the
vertical derivative with the images of local lifts of two
parameter vectors. This gives a well-defined section of
\[
                  K_F\otimes f^*\bigwedge^3 T_{\PP^u}
\]
independent of the lifts. At each marked point it vanishes because
the two parameters can be lifted along the marked section,
whose image is in the fixed original curve.
The bundle $T_{\PP^u}(-1)$ is globally generated with
determinant $\mathcal O(1)$. Its third exterior power embeds
in a direct sum of copies of $\mathcal O(1)$ by duality.
The section must therefore vanish identically by the first
numerical assumption. The total image has dimension at most
two by generic rank, and exactly two as $R_H$ spans the
varying hyperplane. Its closure is an integral surface $S$.
The original curve is contained in $S$, and $R_H$ is its
general hyperplane section by Bertini.

The original curve is not contained in the singular locus
of $S$. Otherwise all $N$ points would be singular on
$R_H$. Its arithmetic genus is at most $2s+1-d$.
Indeed $h^0(\mathcal O_{R_H}(2))\ge d>s+1$ forces
nonspeciality also on this integral curve by Clifford's
inequality, which follows here by multiplying sections of the line bundle with sections
of its residual dualizing sheaf and applying the bilinear
dimension bound and Serre duality. Indeed if both spaces
are nonzero, their product has dimension at least the sum
of their dimensions minus one, by the absence of zero divisors
for a line bundle times a torsion-free sheaf on an integral
curve. This genus is less than $N$.
Thus the original normalized curve lifts to a resolution
$\widetilde S$. Write $A$ for the hyperplane pullback.
The general member of the pulled-back system is smooth,
of genus $q$, and maps birationally to $R_H$. As $A$ is nef
and big, Kawamata--Viehweg vanishing gives
$h^1(\mathcal O_{\widetilde S})\le q$ by restriction to
this member. Its degree there is $s$, whence
$h^0(A)\ge s+2-2q$.

The sections of $A$ restrict injectively to the original
normalization, because its degree $N$ exceeds $s=A^2$.
After restoring the base divisor, we obtain a subspace
$P\subset H^0(K_C)$ containing $U$ of dimension at least
$s+2-2q$. The subspace $P\cap T$ therefore has positive
dimension at least $s+2-2q-g$. On the original moving zeros
the products of $U$ with $P$ are evaluations of sections
on the normalized hyperplane curve of degree $2s$.
The marked points can be taken in the smooth locus of $S$
and off the original base divisor, and the trivializations
change all products by the same coordinate weights.
The evaluation of $P\cap T$ is injective, since the kernel
on $P$ is spanned by the hyperplane section. Multiplying
by one element of $X$ of full support and using
$X^2\cap XY=0$ gives
\[
         d+s+2-2q-g\le2s+1-q ,
\]
where the right side is Riemann--Roch on the normalization
(as $s\ge q$ in the cases at hand, also implied by the
second numerical assumption). This contradicts the third
numerical assumption.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{br:focal}]
First consider moving degree $a\ge3$. Let $B$ be the
normalization of the image, $p$ its genus, $L$ the bundle
defining the induced system on $B$ and $m=N/a=\deg L\ge d$.
The pullbacks of $H^0(L)$, multiplied by the fixed base
section, contain $U$ inside $H^0(K_C)$. Their intersection
with $T$ has dimension $h^0(L)-g$ and evaluates injectively
on the moving zeros. On the quotient the products of this
space with $U$ are independent of $X^2$ on evaluation.
The fibrewise dimension bound gives
\[
            m\ge d+h^0(L)-g\ge d+m+1-p-g .
\]
Thus $p\ge d-u$, and $n\ge3(d-u-1)+1$ suffices.
Degree two was handled in Theorem~\ref{br:residue}.

In the birational case it suffices to exclude $N\le45$ if
$g=6$ and $N\le3d+2$ otherwise. By \eqref{br:small},
$\delta\le1$ for $g=6$ and $\delta\le3$ otherwise.
The symmetric-position results recalled below give a curve through $\Sigma$
of degree at most $k-1+\delta$. Here $k\ge15$ and
$N\ge2k+2\delta+1$, since $N\ge d+2k-1+\delta$.
For clarity, $\delta=0,1$ require respectively
$N\ge2k+1,2k+3$ by \cite[Proposition~1.3(ii),(iii)]{Reid}.
The cases $\delta=2,3$ require $N\ge2k+5,2k+7$ respectively
by \cite[Theorem~2.17(a),(b)]{Petrakiev}. Thus
Proposition~\ref{br:lift} applies.

If $g=6$, then $s=7$ and $q=0$. For $g=7$ one has
$10\le s\le11$ and $q\le2s+1-21$. For $g\ge8$,
$(d-1)/2\le s\le(d+2)/2$ and $q\le3$.
In all cases the hypotheses of Lemma~\ref{br:focus} hold,
giving the required contradiction.
\end{proof}

\section*{Acknowledgment}
OpenAI's ChatGPT contributed to the mathematical arguments,
literature search, drafting and review of this manuscript.

\end{document}